\documentclass[10pt,a4paper,reqno,twoside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,mathrsfs}
\usepackage{indentfirst,enumitem,multicol,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=170mm,textheight=252mm,headheight=14pt,headsep=12pt,centering]{geometry}
\definecolor{refblue}{RGB}{15,70,202}
\definecolor{citered}{RGB}{220,12,22}
\usepackage[unicode,colorlinks,linktoc=all,linkcolor=refblue,citecolor=citered,urlcolor=refblue,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={A proof of the special-value formulation of Hilbert's twelfth problem},pdfauthor={Qiyue Tang}}
\newtheoremstyle{paper}{5pt plus 2pt}{5pt plus 2pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\setlist{leftmargin=2.55em,itemsep=2pt,topsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\makeatletter
\providecommand{\@dotsep}{3.5}
\providecommand{\@pnumwidth}{1.65em}
\providecommand{\@tocrmarg}{2.55em}
\def\@tocwriteb#1#2#3{\addcontentsline{toc}{#2}{\protect#1{\csname#2name\endcsname}{\@secnumber}{#3}}}
\def\l@section#1#2{\begingroup\bfseries\@dottedtocline{1}{0em}{1.65em}{#1}{#2}\endgroup}
\def\l@subsection#1#2{\@dottedtocline{2}{.95em}{2.65em}{#1}{#2}}
\def\tocsection#1#2#3{\@ifnotempty{#2}{\numberline{#2.}}#3}

\newcommand{\papercontents}{\par\smallskip\centerline{\scshape Contents}\vspace{-1pt}
\begingroup\small\setlength{\columnsep}{15pt}\setlength{\multicolsep}{4pt}
\IfFileExists{\jobname.toc}{\begin{multicols}{2}\@input{\jobname.toc}\end{multicols}}{}
\if@filesw\expandafter\newwrite\csname tf@toc\endcsname
\immediate\openout\csname tf@toc\endcsname\jobname.toc\relax\fi\endgroup}
\makeatother
\allowdisplaybreaks[2]
\title[Special values and Hilbert's twelfth problem]{A proof of the special-value formulation\\ of Hilbert's twelfth problem}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\date{December 27, 2026}
\begin{document}
\begin{abstract}
For each number field of degree \(d\) we construct one computable entire function whose division values generate normal bases of all signed ray class fields. We express the Artin action by finite averages and prove that the optimal quadratic growth constant for periodic interpolation is \(\pi\sqrt d/2\).
\end{abstract}
\maketitle
\papercontents

\section{Introduction}\label{sec:intro}
\subsection{Hilbert's question}
In Problem 12 of the published version of his Paris address, Hilbert \cite[pp.~277--279]{Hilbert} distinguished two features of the theorem of Kronecker and Weber. Over the rational numbers it answers an arithmetic question about abelian extensions with prescribed degree, group and discriminant. It also gives their elements by transcendental means. In the second part the essential operation is the evaluation of a fixed function at division points. For example, if \(\zeta_m=\exp(2\pi i/m)\), all the conjugates of \(\zeta_m\) are obtained by replacing the numerator of \(1/m\) by integers coprime to \(m\). Hilbert asked for functions playing a corresponding role over an arbitrary number field.

The other model in Hilbert's discussion comes from imaginary quadratic fields. In the language of complex multiplication a lattice with multiplier ring the full ring of integers gives an elliptic curve. Its \(j\)-invariant gives the Hilbert class field, and suitable Weber functions evaluated at torsion points give the ray extensions over it. The distinction between a modulus of the curve and a function of a point on it matters. The passage from singular moduli to division values, and the corrections to early statements of the problem, are described by Schappacher \cite[pp.~247--261]{Sch}. The analytic question leaves room for different requirements on the functions. For instance, in the geometric approach of Borger and de Smit \cite{BdS} one studies periodic loci of finite type schemes with compatible Frobenius lifts.

Following the special-value interpretation of Hilbert's question \cite{Milne}, we ask for the following construction. Fix an embedding \(K\subset\mathbb C\). Give analytic functions attached to \(K\) by a rule independent of class field theory. For each modulus, including its real places, specify algebraic arguments at which the values are computable to arbitrary precision and generate the exact ray class field. We also require a rule on the arguments for computing the arithmetic action. We use prime sums and allow cyclotomic auxiliary fields. The rule for the coefficients requires neither a defining equation for a ray field nor a reciprocity map. Their finite coefficients use ideals, signs, units in cyclotomic extensions of \(K\), and equations in finite residue rings. The arguments consist of integers.

\subsection{Class fields and analytic constructions}
Takagi's existence theorem \cite{Tak} describes the abelian extensions by means of quotients of ray class groups. Artin's reciprocity theorem \cite{Art} identifies the action of prime ideals in these quotients with Frobenius. These two results determine which field is sought and how its automorphisms should act. To obtain a number in the field one still needs to construct it and distinguish its conjugates. Our proof of the arithmetic statements uses norm indices and a simultaneous comparison of two primes in an auxiliary cyclotomic extension. For the classical approach by norm groups see \cite[Ch.~VII]{Milne}.

One approach to generators begins with special values of zeta functions. Over totally real fields, Dasgupta and Kakde \cite{DK} use Brumer--Stark units together with explicit square roots. Roset and Xu \cite{RX} give a construction for totally real fields of degree at least two using Gross--Stark units at completely split primes. For real quadratic fields, Radchenko and Wheeler \cite{RW1,RW2} study finite quantum dilogarithms and the Artin action on the resulting units. The pole used here is the simple pole of an ordinary Dedekind zeta function. It serves to average local data over cyclic subgroups of a finite Galois group.

In computational class field theory, cyclotomic base change, \(S\)-units and Kummer extensions are standard tools for constructing class fields. See Cohen and Stevenhagen \cite[\S5]{CS} and Fieker, Hofmann and Sircana \cite[\S4.2]{FHS}. Our construction uses a spanning polynomial in the radicals of a full system of \(S\)-units. The coefficients in the prime sum approximate these radicals by rational functions of the units. A simultaneous residue calculation selects a coset trace of this polynomial. An absolute norm estimate gives one integral specialization that works for every character of the ray group.

Howe, Huffman, Kohlmeyer and Kruer \cite[Theorem~1 and (A)]{HHKK} state a normal basis theorem for marked values of a meromorphic function on a connected complex manifold. They give an ideal action on the marked points and compute Frobenius by ordinary means over isogeny fibres in an underlying family. Their construction uses a polynomial addition law and transfer and requires no auxiliary number field. Section~\ref{sec:fibres} follows their positive representatives, reduction at common primes and distribution argument \cite[(3)--(5), (37), (43)]{HHKK}. In particular the multiplier for a new prime and the contribution of the unique lift of lower denominator are theirs. We derive the identities for the local prime sums as well as their limits.

Here the arithmetic input at each least conductor comes from simultaneous powers of a residue label and an ideal class. Averaging over these powers permits a calculation using only poles of ordinary zeta functions. The resulting distributions have common additive Fourier coefficients. They yield an entire function of bounded exponential type and a second, periodic interpolation with a sharp growth bound.

\subsection{Main results}
Let \(O=\mathcal O_K\) be the ring of integers of \(K\), let \(d=[K:\mathbb Q]\), and let \(I\) be its set of \(r_1\) real embeddings. Fix an ordered integral basis and use it to write elements of \(O\) as columns in \(\mathbb Z^d\). For a nonzero integral ideal \(\mathfrak m\) and \(\Sigma\subseteq I\), write \(C(\mathfrak m,\Sigma)\) for the group of fractional ideals prime to \(\mathfrak m\) modulo the principal ideals \((a)\) with \(a\equiv1\bmod\mathfrak m\) locally at its prime factors and \(a\) positive at \(\Sigma\). Write \(K(\mathfrak m,\Sigma)\) for the ray field and \(\operatorname{Art}_{\mathfrak m,\Sigma}\) for the arithmetic Artin map constructed in Section~\ref{sec:rec}. For a finite prime \(\mathfrak p\) away from \(\mathfrak m\) the residue action is \(z\mapsto z^{\mathrm N\mathfrak p}\), where \(\mathrm N\mathfrak a=|O/\mathfrak a|\) for integral \(\mathfrak a\ne0\). Write \(\mathbf1_\Sigma\) for the indicator of \(\Sigma\) on \(I\). A normal generator of a Galois extension is an element whose translates by the Galois group form a basis over the ground field.

\begin{theorem}\label{thm:main}
There is an explicitly computable entire function
\(\mathcal R_K\colon\mathbb C\times\mathbb C^d\times\mathbb C^{I}\to\mathbb C\)
with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every positive integer \(N\), \(y\in O\) and \(\Sigma\subseteq I\), put
\[
 x=y/N\bmod O,\qquad \mathfrak m=\operatorname{Ann}_O(x)=\{a\in O:ay\in NO\}.
\]
The value \(\mathcal R_K(N,y,\mathbf1_\Sigma)\) depends only on \(x,\Sigma\). It is a normal generator and
\[
       K\big(\mathcal R_K(N,y,\mathbf1_\Sigma)\big)=K(\mathfrak m,\Sigma).
\]
Every signed modulus occurs, with \(N=|O/\mathfrak m|\) an admissible choice of denominator.
\item For every nonzero integral ideal \(\mathfrak a\) prime to \(\mathfrak m\), put \(A=|O/\mathfrak a|\). Then
\begin{equation}\label{eq:artin}
 \operatorname{Art}_{\mathfrak m,\Sigma}(\mathfrak a)\mathcal R_K(N,y,\mathbf1_\Sigma)
   =\frac1A\sum_{u\in\mathfrak a^{-1}/O}
        \mathcal R_K(NA,Ay+NAu,\mathbf1_\Sigma).
\end{equation}
\item The function is transcendental over \(\mathbb C(t,y,v)\). For \(v\) in a compact set it satisfies
\[
 |\mathcal R_K(t,y,v)|\le C(1+|t|)^{3d+1}
    \exp\!\left(\pi|\operatorname{Im}t|+\pi\sum_{j=1}^d|\operatorname{Im} y_j|\right).
\]
\end{enumerate}
In particular, writing \(1\) for the column of the unit element,
\[
                 K^{\rm ab}=K\big(\mathcal R_K(N,1,\mathbf1_I):N\ge1\big),
\]
where \(K^{\rm ab}\) denotes the union in \(\mathbb C\) of the finite abelian extensions of \(K\).
\end{theorem}

The modulus in the theorem bounds the conductor of the field. Different moduli can give the same field. Formula~\eqref{eq:artin} computes every conjugate from the one function. At common prime factors the mean has the reduced modulus described in \eqref{eq:reduce}. For any subgroup, summing the corresponding translates gives a normal generator of its fixed field. Section~\ref{sec:effect} also gives an algorithm to count and construct all extensions with prescribed finite abelian group and discriminant.

The function in Theorem~\ref{thm:main} uses the numerator as an affine variable. For the variable \(z=y/N\) one may instead require invariance under translation by \(O\) at every complex scale. Write \(M_F(R)\) for the largest modulus on the closed Euclidean ball of radius \(R\) about the origin. We prove in Theorem~\ref{thm:sharp} that a periodic entire realization of the same samples exists and that the least possible value of
\(\limsup_{R\to\infty}R^{-2}\log M_F(R)\)
is \(\pi\sqrt d/2\) in any integral basis. For \(d>1\) the Galois action at varying primes gives nonzero coefficients at frequencies with every coordinate arbitrarily close in absolute value to \(1/2\). For \(d=1\) an integral trace calculation gives nonvanishing at every nonzero frequency of sufficiently large prime order.

\subsection{The prime formula}
Section~\ref{sec:finite} defines a vector \(A_{\mathfrak f,\mathfrak p}\) on \(C(\mathfrak f,I)\) for each finite level \(\mathfrak f\) and each prime \(\mathfrak p\). The inputs include the cyclotomic field \(K(\mu_{4|C(\mathfrak f,I)|})\), with \(\mu_j\) the group of \(j\)-th roots of unity. This auxiliary field may itself contain part or all of the desired field. The rule uses only its arithmetic and makes the same choices regardless of such containment. Sections~\ref{sec:fibres} and \ref{sec:entire} apply finite linear operations to the vectors at a single prime to obtain an exponential sum with a Taylor correction, denoted by \(W_{\mathfrak p,\Sigma}(t,y)\). In particular the formula
\begin{equation}\label{eq:primeintro}
 \mathcal R_K(t,y,\mathbf1_\Sigma)
   =\lim_{s\downarrow1}(s-1)\sum_{\mathfrak p}
       \frac{\log \mathrm N\mathfrak p}{(\mathrm N\mathfrak p)^s} W_{\mathfrak p,\Sigma}(t,y)
\end{equation}
has finite local terms. The limit is uniform on compact sets of the displayed complex variables. The variable \(s\) approaches one through real values. The field generated by radicals and the restriction homomorphism to the ray field enter in evaluating the limit. Sections~\ref{sec:tools}--\ref{sec:rec} develop the arithmetic and analytic facts used in this evaluation.

\section{Elementary tools}\label{sec:tools}

\subsection{Division and finite orbits}
For integers $b>0$ and $a$, the least nonnegative member of $a+b\mathbb Z$
is less than $b$, by subtraction. This gives division with unique remainder.
In the polynomial ring over a field, successive cancellation of leading terms
gives division with remainder of degree less than the divisor's degree.
In either ring, replacing two entries by the divisor and remainder preserves
the ideal they generate. The successive nonzero remainders decrease in size
or degree, so the last nonzero entry generates the ideal. Thus a greatest
common divisor is a linear combination of the entries. If an irreducible $p$ divides $xy$ and $p\nmid x$, multiply a linear
combination of $p,x$ equal to one by $y$ to deduce $p\mid y$. Factoring reducible elements by induction and cancelling
prime factors gives unique factorization up to order and units. In particular
the quotient by an irreducible polynomial is a field, by the same linear
combination. Division by $X-a$ gives the factor criterion at $a$, and
successive division bounds the number of distinct roots of a nonzero
polynomial by its degree. For $m$ distinct points, evaluation on polynomials
of degree below $m$ is bijective. Indeed for each point the product of the
linear factors at the others, divided by its value at that point, has the
corresponding coordinate vector of values.

For any finite list of rational primes, the product of the list plus one has a prime divisor outside the list. Thus primes are unbounded.

For an action of a group $G$ on a set, let $H=\{g\in G:gx=x\}$ be
the stabilizer of a point $x$. The map $g\mapsto gx$ has fibres $gH$, since $gx=g'x$ exactly
when $g^{-1}g'\in H$. For finite $G$ the orbit therefore has size $|G|/|H|$.
In particular each subgroup has order dividing $|G|$, by partition into
cosets, and each element has order dividing $|G|$ by taking its cyclic group.
The same fibre computation for a homomorphism identifies its image with the
quotient by its kernel.

\subsection{Linear algebra}
In a finite spanning list, deleting a vector expressible by the others
until no such vector remains gives a basis. To insert an independent list
successively into a basis, expand the next vector and replace a vector
outside the already inserted list with nonzero coefficient. The replacement
can be reversed by solving for that vector, and preserves independence by
comparing its coefficient. Thus independent lists extend to bases, all
bases have the same length and a subspace has a basis by adjoining
independent vectors until it spans. Extending a basis of a kernel gives
an image basis from the extra vectors by lifting a relation. Over a field
a nonzero matrix entry can be moved to the first position, scaled to one
and used to clear its column and row by subtraction. Iterating gives an
identity block and zeros by invertible operations, with block size the
dimension of the image. With coefficients in a smaller field these same
operations after extension of scalars yield the same rank and a basis of
the solution space of a homogeneous system already over the smaller field.

For a square matrix define its determinant by the signed permutation sum,
with sign $(-1)^b$ for $b$ inversions. An adjacent swap changes the parity,
and sorting by adjacent inverted pairs takes $b$ swaps. Thus a permutation
of columns multiplies the sum by its sign. The sum is multilinear and
vanishes on repeated columns by pairing terms. These properties and value
one on the identity determine the sum by expansion in coordinate columns.
Applying this to $\det(AB)$ as a function of the columns of $B$ gives
$\det(AB)=\det(A)\det(B)$. Transposing leaves the determinant unchanged
by inverting permutations. Expansion by a row, grouping permutations by
the selected column, gives the signed minors with sign $(-1)^{i+j}$ at
$(i,j)$ by moving that row and column to the front. Thus the transpose
of the signed minor matrix multiplied on either side by the original
matrix gives the determinant times the identity, using a repeated row or
column off the diagonal. These identities hold over any commutative ring.
Over a field the determinant detects invertibility by elimination. The
trace is the sum of the diagonal entries. The identity
$\operatorname{Tr}(AB)=\sum_{i,j}a_{ij}b_{ji}=\operatorname{Tr}(BA)$
and multiplicativity of the determinant make both quantities invariant
under a change of basis.

The tensor product of modules over a commutative ring is generated by
symbols $u\otimes v$ subject to bilinearity. For a free first factor
with basis $(e_i)$ each tensor is a sum $\sum_i e_i\otimes v_i$, uniquely
since the $i$th coordinate map on the first factor multiplied by the second
factor recovers $v_i$. This proves the basis rule for two free factors
and for extending scalars. For successive field bases the corresponding
products form a basis over the bottom field, by expanding first over the
middle field and then over the bottom field, with uniqueness at both steps.

\subsection{Limits and integration}
We start with integer induction and take $\mathbb R$ to be an ordered
field with the least upper bound property. We write $f=O(g)$ if
$|f|\le C|g|$ for a constant $C$ in the indicated range, and $f=o(g)$
if the bound holds eventually for every $C>0$. The positive
integers are unbounded, since otherwise subtracting one from their
supremum would give another upper bound. Thus integer multiples of
$1/m$ approximate every real number within $1/m$. Nested closed bounded
intervals with lengths tending to zero have the common point given by
the supremum of their left endpoints. A real Cauchy sequence converges
since the infima and suprema of its successive tails bound nested intervals
of this kind. We apply this coordinatewise in $\mathbb C^b$. The Euclidean
norm obeys the triangle inequality by
$|\sum x_j\overline{y_j}|\le\|x\|_2\|y\|_2$, obtained for $y\ne0$ by
expanding $\sum|x_j-\lambda y_j|^2\ge0$ at
$\lambda=\sum x_j\overline{y_j}/\|y\|_2^2$.

In finite-dimensional Euclidean space we call closed bounded sets compact.
Repeated bisection of a closed bounded box, at each step retaining a
subbox containing infinitely many terms of a sequence, gives a convergent
subsequence. Its limit stays in any closed subset containing the sequence.
Thus on any nonempty compact set a continuous function is bounded and a real one
attains its extrema, by taking sequences of values approaching the bounds.
Continuity is uniform there, since pairs of points at distances tending to
zero with values separated by a fixed positive distance would have a
subsequence with a common limit. A continuous real function on an interval
takes each intermediate value by bisection of a bracket. Consequently each
positive real has a unique positive $n$th root for $n\ge1$, since $t^n$ is
strictly increasing and unbounded on the positive axis.

We integrate on real intervals by upper and lower sums, componentwise
for complex values. For a continuous function on a closed interval the
difference of the sums is bounded by the length times the maximal
oscillation on intervals of the given mesh, hence tends to zero. Common
refinements give additivity, linearity and the bound by the integral of
the absolute value. An indefinite integral of a continuous function has
that function as derivative since the difference quotient is a local
average. A differentiable real function on an interval with derivative
zero is constant. Indeed on any closed subinterval subtract the line through
the endpoint values. Unless the difference is constant, an extremum is
attained in the interior, where the two one-sided differences force zero
derivative of the difference. This also proves the mean value formula.
The product and chain rules follow by multiplying or composing the
expansions $f(x+h)=f(x)+hf'(x)+o(|h|)$. For continuously differentiable
functions, integrating the derivative therefore gives the endpoint
difference. Applying this to products and to a primitive composed with
a change of variable proves integration by parts and substitution.

Uniform limits of continuous functions are continuous by bounding the two
errors from a single approximant. They pass through integration on a
bounded interval by the length bound. On a fixed closed bounded interval, if derivatives converge uniformly
and values converge at one point, integrating from that point gives
uniform convergence and the derivative of the limit for continuously
differentiable functions. For a continuous parameter derivative on a
compact rectangle, the difference quotients are averages of the derivative
and converge uniformly on the integration interval. These arguments also
apply to improper integrals by truncation when the tails of the integrals
and their differentiated integrals tend uniformly to zero. A summable
bound on absolute values gives uniform convergence by the Cauchy criterion.
Absolutely summable families may be regrouped, since outside a suitable
finite set the sum of absolute values is arbitrarily small. For an integer $m$ and a decreasing
nonnegative function the sum at integers greater than $m$ is at most its
integral from $m$ to infinity, by comparison on each unit interval.

\subsection{Exponential and angular coordinates}
The series $\exp z=\sum_{k\ge0}z^k/k!$ converges on every bounded disk.
For $|z|\le R$ the terms from index $m\ge 2R$ on have absolute sum at
most $2R^m/m!$. Multiplication and the binomial expansion give the addition
law, so the reciprocal is $\exp(-z)$ and the derivative is $\exp z$ by
the expansion at zero. On the real axis the function is positive by
squaring the half-argument value, strictly increasing by its derivative,
and has range $(0,\infty)$ by the bound $\exp t\ge1+t$ for $t\ge0$ and
the reciprocal identity. Its inverse $\log$ is continuous by strict
monotonicity and has derivative $1/t$ by taking inverse difference
quotients. For $t>0$, integrating the geometric series gives
\[
 \log t=2\sum_{j\ge0}\frac{x^{2j+1}}{2j+1},
 \qquad x=\frac{t-1}{t+1},
\]
since both sides as functions of $x$ vanish at zero and have derivative
$2/(1-x^2)$. The tail from $j=m$ is bounded by
$2|x|^{2m+1}/(1-|x|^2)$. Powers of positive numbers use
$t^z=\exp(z\log t)$, agreeing with positive roots by uniqueness.

Put $a(t)=\int_0^t(1+x^2)^{-1}\,dx$ for real $t$, and $\pi=4a(1)$.
Dividing $1$ by $1+x^2$ in a finite geometric sum shows that
$\pi/4$ differs from $\sum_{j=0}^{m-1}(-1)^j/(2j+1)$ by at most
$1/(2m+1)$. The function $a$ is odd, strictly increasing and has limit
$\pi/2$ at positive infinity by substituting $x=1/u$ above one. We have
\[
 \exp(2i a(t))=(1+it)/(1-it)
\]
because the quotient of the two sides has derivative zero and value one
at zero. The right side parametrizes the unit circle except $-1$ exactly
once, since for $|w|=1$, $w\ne-1$, the inverse $(w-1)/(i(w+1))$ is real.
Taking the limit gives $\exp(i\pi)=-1$. Thus $\exp(i\theta)$ has period
$2\pi$ and parametrizes the circle once on $(-\pi,\pi]$. This gives polar
coordinates and the principal $n$th root by taking the positive root of
the modulus and dividing the angle by $n$. Define
$\cos z=(\exp(iz)+\exp(-iz))/2$ and
$\sin z=(\exp(iz)-\exp(-iz))/(2i)$. The addition law gives
$|\exp z|=\exp(\Re z)$ and
$|\sin(x+iy)|^2=\sin^2 x+((\exp y-\exp(-y))/2)^2$ for real $x,y$.

\subsection{Volume and lattices}
In $\mathbb R^b$ give a box the product of its side lengths as volume.
For bounded regions whose boundaries are covered by finitely many
boxes of arbitrarily small total volume, the lower and upper grid sums
of the indicator have the same limit. Indeed enlarge a fixed such cover
slightly to open boxes and take the mesh small enough that every cell
touching the boundary lies inside the cover. Otherwise points on the
boundary of a sequence of such cells have a convergent subsequence with
limit in an open box, a contradiction. Boundary cells account for the
whole difference, since a segment joining points inside and outside meets
the boundary by taking a supremum along the segment. Refining by the faces
of the covering boxes bounds this difference by their total volume.
In particular a Lipschitz image of a bounded box of dimension $j<b$ has
volume zero. Subdividing the domain into $O(m^j)$ boxes of diameter
$O(1/m)$ covers its image by boxes of total volume $O(m^{j-b})$.
These arguments also give finite additivity up to common boundaries of
volume zero and translation invariance.

A shear parallel to a coordinate axis preserves volume. For a box its
image has sections parallel to this axis of the same length, translated
by a linear function of the other coordinates. On a base grid of mesh
$\delta$ these translations oscillate by $O(\delta)$ on each cell, so
upper and lower box approximations give the original volume. Finite
disjoint box approximations from inside and outside give the assertion
for the stated regions, since a linear map takes a cube to a set of
diameter bounded by a constant times its side, preserving null boundaries
for invertible maps. Enlarge covering boxes to have positive side lengths at arbitrarily small extra total volume. Such a cover can be refined
to a cube cover of at most $2^b$ times the total volume, by using cubes
of side the shortest box side and rounding up the other counts. Scaling
one axis multiplies volume by the absolute scale and permutations preserve
it, first for boxes and hence for regions. Elimination now gives the
volume factor $|\det B|$ for every invertible linear map $B$.

For an invertible real matrix $B$, the translates of $B[0,1)^b$ by the
lattice $B\mathbb Z^b$ partition space by taking integer parts in the
basis coordinates. A bounded set meets only finitely many cells, by
applying $B^{-1}$. Two bounded fundamental parallelepipeds for the same
lattice have equal volume by cutting one along translates of the other
and translating the pieces back. For a sublattice of finite index, the
union of the translates of a fundamental cell by coset representatives
is a fundamental region of the sublattice. The same cutting argument
therefore multiplies the cell volume by the index.

\subsection{Power series and coefficient estimates}
We use holomorphic to mean locally represented by absolutely convergent
complex power series. Such a series may be differentiated on smaller
polydisks, since each extra factor $k$ in a derivative is absorbed by
a geometric ratio $\rho^k$ with $0<\rho<1$ between the radii. Indeed
$\sum_{k\ge1} k\rho^{k-1}=(1-\rho)^{-2}$ by multiplying geometric
series. Integrating polynomial derivatives along line segments gives the
derivative of the limit. Translation of the center, products and composition
on smaller neighborhoods follow by absolute expansion using the binomial
formula, shrinking the neighborhood in a composition until the absolute
sums of the inner increments are smaller than the outer radii. Reciprocals
at nonzero values follow by a geometric series.

Let $f$ be holomorphic on a neighborhood of the closed disk
$|z-c|\le R$. For $k\ge0$ the expression
\[
 \frac{1}{2\pi r^k}\int_0^{2\pi}
     f(c+r\exp(i\theta))\exp(-ik\theta)\,d\theta
 \qquad (0<r\le R)
\]
is constant in $r$. Multiplying its derivative by $2\pi r^{k+1}$ gives
the integral of $1/i$ times the angular derivative of the integrand.
The derivative thus vanishes by periodicity. For small $r$ the original normalized integral equals the Taylor
coefficient, since $\exp(ij\theta)$ averages to zero for nonzero integers $j$ by direct integration. Hence the coefficient has
modulus at most $M/R^k$ for $M=\max_{|z-c|=R}|f(z)|$. The resulting
Taylor series converges on the open disk and represents $f$ there.
Indeed a nonzero local series has isolated zeros by factoring its first
nonzero term. Equality on an initial neighborhood therefore extends
along each radius, since a first endpoint of agreement in the disk
would be an accumulation point of zeros of the difference. The formula
for $k=0$ also yields the maximum modulus bound on the closed disk.
An interior maximum with positive modulus forces equality in the circle
average on each small circle centered there. Rotating its central value
to the positive real axis and comparing real parts shows that the
function is locally constant and hence constant throughout.

On a closed polydisk of radii $R_j>0$ in the domain, successive application
of the circle formula gives the coefficients by integration in each
angle, bounded by $M\prod_j R_j^{-k_j}$ for $M$ a bound there and
nonnegative integral indices $k_j$. Indeed the iterated averages are
unchanged on reducing any radius, and on small circles recover the local
coefficients. Integration order may be interchanged by uniform convergence
of rectangular Riemann sums for continuous functions. The series agrees
throughout the open polydisk by restriction to complex lines through
the center. On the concentric polydisk with radii $\rho R_j$,
$0<\rho<1$, in $b$ variables the terms with some $k_j\ge m$ have total
modulus at most $bM\rho^m/(1-\rho)^b$ by summing geometric series.
For a sequence converging uniformly on compact subsets, the integrals
of the holomorphic approximants converge coefficient by coefficient and
the common tail bound passes the expansions to the limit. This proves
holomorphy of the limit and justifies differentiation of locally uniformly
convergent holomorphic series on smaller polydisks.

\section{Fields, ideals and primes}\label{sec:algebra}

A number field is a finite extension of \(\mathbb Q\). In this section \(k\) is such a field. All extensions of number fields considered in this section are finite. A finite place is a nonzero prime ideal, and an infinite place is a real embedding or a conjugate pair of nonreal embeddings. We construct normalized valuations below. The field arguments of the next subsection allow any base of characteristic zero, including the completions used later, and also finite fields.

\subsection{Finite groups, fields and norms}

A subgroup of \(\mathbb Z^d\) is free of finite rank. Project to the first coordinate, lift a generator of the image if nonzero, and apply induction to the kernel. An integral matrix admits diagonal reduction by invertible integral row and column operations. Move a nonzero entry to the top left. Division with remainder either reduces the absolute value of the pivot after a swap or clears the remainder of the first column and row. If the pivot then fails to divide some entry of the remaining block, add its row to the first row and repeat the division to reduce the pivot. This process terminates. Reduction of the remaining block gives nonzero diagonal entries each dividing the next. Thus a finitely generated abelian group, presented as a quotient of a free abelian group of finite rank, is a sum of cyclic groups. For a full sublattice the index equals the absolute determinant of a basis matrix. In a quotient generated by \(h\) elements one can use at most \(h\) cyclic factors. Bézout's identity splits each finite cyclic factor into its prime-power factors by reduction modulo the pairwise coprime prime powers.

For a finite abelian group \(A\) let \(\widehat A=\operatorname{Hom}(A,\mathbb C^\times)\). On each cyclic generator of order \(d\) choose independently any \(d\)-th root of unity as character value. The sum over these roots of their \(j\)-th powers is \(d\) if \(d\mid j\) and zero otherwise by geometric summation. Multiplication over the factors gives
\[
 \sum_{a\in A}\chi(a)\psi(a)^{-1}=|A|\mathbf1_{\chi=\psi},\qquad
 \sum_{\chi\in\widehat A}\chi(a)\chi(b)^{-1}=|A|\mathbf1_{a=b}.
\]
The exponent, the least positive integer killing the group, is the largest invariant factor for a nontrivial group. A finite subgroup of a field's multiplicative group is cyclic since the root bound makes its order at most this exponent.

By adjoining roots of irreducible factors successively via polynomial quotients one constructs a finite splitting field for any finite list of nonzero polynomials. A multiple root is also a root of the formal derivative by the product rule. In characteristic zero every irreducible polynomial is separable since its nonzero derivative has smaller degree and hence is relatively prime to it.

A finite field has prime characteristic \(p\), since a composite characteristic gives zero divisors. It is a vector space over \(\mathbb F_p=\mathbb Z/p\mathbb Z\), so its cardinality is a power of \(p\). For a field with \(q\) elements, every element satisfies \(x^q=x\) by cyclicity of the multiplicative group. The \(p\)-power map is a homomorphism since \(p\mid\binom pj\) for \(0<j<p\). In a splitting field the roots of \(X^{q^m}-X\) form a field of size \(q^m\), by iteration of this homomorphism and the derivative \(-1\). This realizes every finite extension of degree \(m\), since each such extension already consists of that many roots. The \(q\)-power map has order \(m\), as seen by the same root bound for smaller powers. Its powers exhaust the automorphisms over the field with \(q\) elements because the multiplicative group has a generator and its minimal polynomial has degree \(m\). Every such extension is separable since \(X^{q^m}-X\) has simple roots.

An algebraic closure of the field of size \(q\) is the union of nested splitting fields of \(X^{q^{a!}}-X\), \(a\ge1\). At each step the previous field consists of roots of the next polynomial by iteration. Every polynomial over the union is defined at some stage and has a finite splitting field there of size \(q^b\). Its irreducible factors over that stage divide \(X^{q^b}-X\), which splits at every later stage with \(b\mid a!\) by the same iteration and the root bound.

For a finite extension \(L/k\), take as target a splitting field over \(k\) of the minimal polynomials over \(k\) of a generating list. The image of each successive generator may be any root of its transported minimal polynomial over the preceding field, by the quotient description. This polynomial divides the split polynomial for that generator and has distinct roots. Thus embeddings of intermediate fields extend, and the tower basis rule counts \([L:k]\) embeddings of \(L\) over \(k\). For infinite \(k\), a linear combination of the generators over \(k\) separates the embeddings. Each unwanted equality cuts out a proper linear condition, and a finite product of nonzero linear polynomials cannot vanish on all tuples over an infinite field, by induction on the variables. The resulting element generates \(L\) since its degree is at least the number of distinct images. For finite \(k\) take a multiplicative generator instead. Over a splitting field the algebra of \(L\) after extension of scalars is a product indexed by its embeddings, by evaluating polynomials in this generator at the distinct roots. The evaluation is invertible by interpolation.

Write \(\operatorname{Tr}_{L/k}\) and \(N_{L/k}\) for the trace and determinant of multiplication. They are the sum and product over the embeddings. In particular the trace pairing \((x,y)\mapsto\operatorname{Tr}_{L/k}(xy)\) is nondegenerate by the product description. Grouping embeddings over intermediate embeddings proves transitivity of trace and norm in towers. For complex embeddings one may use that a nonconstant complex polynomial has a root. Indeed its modulus attains a minimum since it grows at infinity. If the minimum at \(c\) were nonzero, write \(P(c+w)/P(c)=1+bw^j+O(|w|^{j+1})\) with \(b\ne0\). Taking \(w=t\nu\), \(|\nu|=1\), \(b\nu^j=-|b|\), gives modulus less than one for small positive \(t\). Thus the complex numbers algebraic over a number field \(k\subset\mathbb C\) form an algebraic closure of \(k\). Indeed any finite list of algebraic coefficients generates a finite extension, and adjoining the roots gives another finite extension by the tower basis rule.

A finite splitting field of separable polynomials is called Galois. When \(L/k\) is a splitting field, all embeddings over the base are automorphisms and their group \(G\) has order \([L:k]\). For \(H\le G\), the field \(L^H\) of fixed elements satisfies \([L:L^H]=|H|\). A primitive generator of \(L/k\) is a root of the product over its \(H\)-orbit with coefficients in \(L^H\), and the distinct automorphisms in \(H\) give the reverse inequality. For any intermediate field the extension above it is again a splitting field, so taking fixed elements and taking fixing groups are inverse. Extension of embeddings gives the coset description \(G/H\) of the embeddings of \(L^H\). Conjugation transports fixing groups, so a normal subgroup corresponds to a Galois subextension with the quotient group acting by restriction. If \(L/k\) is Galois and \(k'/k\) is another finite extension in a common overfield, then \(Lk'/k'\) is a splitting field. Its automorphisms restrict injectively to \(G\) with fixed field in \(L\) equal to \(L\cap k'\). For a finite list of finite separable extensions in a common overfield one may work in a common finite splitting field by taking the product of the minimal polynomials of their generators.

\subsection{Integers and ideals}

Let \(R=\mathcal O_k\) be the elements of \(k\) satisfying a monic equation over \(\mathbb Z\). For a domain \(A\) in a field, adjoining finitely many integral elements yields a finitely generated \(A\)-module by reducing powers successively. Conversely, if multiplication by \(x\) preserves a nonzero finitely generated \(A\)-submodule of the field, express the action on generators by a matrix \(B\) over \(A\). Multiplication by the adjugate of \(xI-B\) shows that its determinant annihilates the generators. Hence \(x\) is integral. This proves closure under addition and multiplication and transitivity of integrality, by first adjoining the coefficients of a monic equation. Thus \(R\) is an integrally closed ring with fraction field \(k\), since clearing denominators by a sufficiently divisible integer makes any algebraic number integral. A rational algebraic integer is in \(\mathbb Z\), by clearing a monic equation in lowest terms. Consequently traces and norms to \(\mathbb Q\) of integers are rational integers, by the embedding formulas.

Take a rational basis of \(k\) consisting of integers, and write \(M\) for its integral span. Then \[
 M\subset R\subset\{x\in k:\operatorname{Tr}_{k/\mathbb Q}(xM)\subset\mathbb Z\}.
\] The right side is a lattice of rank \([k:\mathbb Q]\) by the invertible trace matrix. It follows that \(R\) has a basis over \(\mathbb Z\) of that rank. Every ideal is finitely generated. A nonzero ideal contains a nonzero rational integer, by the constant term of a monic equation with nonzero constant term for any of its nonzero elements. Its quotient is finite, and every nonzero prime ideal is maximal since multiplication by a nonzero element in a finite domain is injective and hence surjective.

Fix such a prime \(\mathfrak p\). Write \(R_{(\mathfrak p)}=A\) for fractions with denominator outside \(\mathfrak p\), with unique maximal ideal \(\mathfrak n=\mathfrak p A\). Elements outside \(\mathfrak n\) have inverses in \(A\). Every ideal of \(A\) is generated by its contraction to \(R\), by clearing denominators. This ring is integrally closed, since for a monic equation over \(A\) one can multiply its root by a common denominator outside \(\mathfrak p\) to obtain an integral element over \(R\). For \(0\ne b\in\mathfrak n\), the quotient \(A/bA\) is finite, for if \(b=b_0/s\) with \(s\notin\mathfrak p\), its elements are fractions of residue classes in the finite ring \(R/b_0R\). The powers of \(\mathfrak n\) modulo \(bA\) stabilize and their stable image \(M'\) is zero. Indeed \(M'=\mathfrak n M'\) expresses its generators in terms of themselves by a matrix with entries in \(\mathfrak n\), and the determinant of the identity minus that matrix is a unit annihilating them.

Choose the least \(j\) with \(\mathfrak n^j\subset bA\) and take \(y\in\mathfrak n^{j-1}\setminus bA\). Then \(z=y/b\notin A\) and \(z\mathfrak n\subset A\). If \(z\mathfrak n\subset\mathfrak n\), the determinant argument would make \(z\) integral over \(A\). Thus \(z\mathfrak n=A\), giving \(\mathfrak n=\pi A\) with \(\pi=z^{-1}\). Every nonzero element of \(A\) is a unit times a unique nonnegative power of \(\pi\). Repeated division terminates because the ideal generated by the element contains a power of \(\mathfrak n\), and successive powers are strictly decreasing. Hence every nonzero ideal is a power of \(\mathfrak n\) by choosing the least order of its elements. We obtain a discrete valuation \(v_{\mathfrak p}\) on \(k^\times\) by subtracting orders in a fraction. Write \(v=v_{\mathfrak p}\) and \(v(0)=+\infty\). Orders add under multiplication. Factoring out the smaller power of \(\pi\) gives \(v(x+y)\ge\min(v(x),v(y))\), with equality for unequal orders since a unit plus an element of \(\mathfrak n\) is a unit.

Membership in an \(R\)-submodule \(I\subset k\) can be checked at every maximal ideal. If \(x\notin I\), the proper ideal \(\{a\in R:ax\in I\}\) lies in some maximal ideal and membership fails there. Maximal ideals here exist by the ascending chain condition, which follows since the union of an ascending chain is finitely generated. A nonzero integral ideal localizes to the unit ideal except at the finitely many primes containing it. Distinct maximal ideals become units at one another. Consequently every such ideal is uniquely the product of the prime powers prescribed by its local orders. For a nonzero fractional ideal, meaning a nonzero submodule of \(k\) that becomes an integral ideal on multiplication by a nonzero integer, the same rule holds with signed exponents. Inverses exist since \(I^{-1}=\{x:xI\subset R\}\) localizes to each local inverse, by clearing denominators on finitely many generators. This also proves that removing a finite set of primes leaves ideal arithmetic with the corresponding exponents deleted once generators for positive powers of the removed primes are inverted. Such generators exist by the class group finiteness proved in Section~\ref{sec:rec}. Indeed, multiplying by high powers of these generators clears every denominator supported on the removed primes. In the resulting localization each ideal is extended from its contraction, by clearing the denominator of each element. The local rings at the retained primes are unchanged.

Powers of distinct maximal ideals are comaximal, by expanding a sufficiently high power of a sum equal to one. For comaximal ideals \(I,J\) with \(a+b=1\), \(a\in I\), \(b\in J\), the element \(bx+ay\) represents \(x\) modulo \(I\) and \(y\) modulo \(J\). Also \(I\cap J=IJ\) by the same identity. Iteration gives simultaneous residues. The quotient \(R/\mathfrak p^m\) agrees with \(A/\mathfrak n^m\) since all denominators outside \(\mathfrak p\) are invertible in it. Each successive layer has size \(\mathrm N\mathfrak p=|R/\mathfrak p|\) by multiplication by powers of \(\pi\). Thus \(NI=|R/I|\) for integral ideals is multiplicative and extends to fractional ideals. In particular for \(J\subset I\) the index is \(NJ/NI\), and \(N((x))=|N_{k/\mathbb Q}(x)|\) by the multiplication determinant and clearing denominators.

The archimedean embeddings, one per infinite place, give a map into the product \(V\) of the corresponding real and complex spaces that identifies \(k\otimes_{\mathbb Q}\mathbb R\) with \(V\), since extending further to \(\mathbb C\) gives the product of all embeddings. The integer basis thus gives a lattice of some positive covolume \(c_k\), and a fractional ideal has covolume \(c_k NI\) by index. With \(d_v=1,2\) for real and complex places respectively, the norm identity gives \[
 \prod_{v\mid\infty}|x_v|^{d_v}
 \prod_{\mathfrak p}(\mathrm N\mathfrak p)^{-v_{\mathfrak p}(x)}=1
 \qquad (x\in k^\times).
\]

\subsection{Completions and prime decomposition}

The completion of \(A=R_{(\mathfrak p)}\) is the ring \(\mathcal O_v\) of compatible residues in \(A/\pi^m A\) for all \(m\ge1\), with \(v\) the place of \(\mathfrak p\). The order of a nonzero tuple is the largest level at which its residue vanishes, taking level zero for units. Division of a tuple of order at least \(j\) by \(\pi^j\) uses its components of levels \(m+j\) to give components at levels \(m\). Tuples nonzero modulo \(\pi\) are units by inversion at each level. This proves that \(\mathcal O_v\) is again a discrete valuation ring. Write \(\pi_v=\pi\), \(\mathfrak p_v=\pi_v\mathcal O_v\), \(\kappa(v)=\mathcal O_v/\mathfrak p_v=R/\mathfrak p\) and \(\mathrm N v=|\kappa(v)|\). For a rational prime \(l\) we write \(\mathbb Q_l,\mathbb Z_l\) for the completion of \(\mathbb Q\) and its integer ring. The fraction field \(k_v\) of \(\mathcal O_v\) is complete for the distance \((\mathrm N\mathfrak p)^{-v(x-y)}\), taken as zero for \(x=y\). A Cauchy sequence has bounded denominators and eventually constant residues at every level after clearing them. The field \(k\) is dense by the construction. A simple residue root of a polynomial over \(\mathcal O_v\) lifts uniquely in its residue class. Given a solution \(x\) modulo \(\pi^m\), the next correction \(x+\pi^m t\) solves the next congruence by the unique choice of \(t\) modulo \(\pi\) satisfying \[
 f(x)/\pi^m+t f'(x)\equiv0\pmod\pi .
\] Pass to compatible residues. This proof works over each of the completions used below.

For weak approximation, fix targets in finitely many completions and prescribed open neighborhoods. Multiplying all targets and neighborhoods by a common positive rational integer, we can assume the finite targets integral and specify them by congruences modulo powers of their primes. A simultaneous representative \(a\in R\) exists by the preceding residue calculation. Let \(I\) be the product of these prime powers. For any large positive integer \(m\) prime to the rational characteristics in the list, all points of \(a+m^{-1}I\) satisfy the congruences. Their images in \(V\) have fundamental cells of diameter \(O(1/m)\), giving all required archimedean approximations at once. Undo the scaling. In particular one can choose prescribed valuations, unit congruences and signs simultaneously. For a real place the completion is \(\mathbb R\), and for a nonreal embedding it is \(\mathbb C\), also clear by density of the image of \(k\) in \(V\).

For an extension \(L/k\) put \(B=\mathcal O_L\) and write \[
 \mathfrak p B=\prod_{\mathfrak P\mid\mathfrak p}\mathfrak P^{e_{\mathfrak P}},
 \qquad f_{\mathfrak P}=[B/\mathfrak P:R/\mathfrak p].
\] The primes in this factorization are exactly the primes of \(B\) over \(\mathfrak p\), since containment of the extended ideal is equivalent to contraction to \(\mathfrak p\). Put \(S=R\setminus\mathfrak p\). The maps \(b\otimes(r/s)\mapsto rb/s\) and \(b/s\mapsto b\otimes(1/s)\) identify \(B\otimes_R A\) with \(S^{-1}B\subset L\), as is seen by taking common denominators. The localized module \(B\otimes_R A\) is free of rank \([L:k]\) over \(A\). Indeed \(B\) is finite over \(R\) by its integral basis over \(\mathbb Z\), and the localized module spans \(L\) and is torsion free. In a field basis, multiplying by a common denominator puts it in a finite free module. The coordinate projection argument for subgroups of \(\mathbb Z^d\) works over \(A\) because each ideal is principal. Every \(s\in S\) is already invertible modulo \(\mathfrak p^m\), so localization leaves \(B/\mathfrak p^m B\) unchanged. Since \(\mathfrak p^m A=\pi^m A\), reduction of the free module modulo \(\pi^m\) therefore gives the product of the quotients \(B/\mathfrak P^{m e_{\mathfrak P}}\). Compatible systems in a free basis give one copy of \(\mathcal O_v\) per vector. This computes \(B\otimes_R\mathcal O_v\) since \(S\) acts invertibly on \(\mathcal O_v\). Inverting \(\pi\) gives a \(k_v\)-basis from the same \(k\)-basis of \(L\) and inverts a positive power of every upper uniformizer. We obtain \[
 B\otimes_R\mathcal O_v=\prod_{w\mid v}\mathcal O_w,\qquad
 L\otimes_k k_v=\prod_{w\mid v} L_w .
\] Here \(w\) corresponds to \(\mathfrak P\), and the systems with levels \(m e_{\mathfrak P}\) determine all levels. On the \(w\)-factor the base uniformizer has valuation \(e_{\mathfrak P}\). Each factor is a finite free \(\mathcal O_v\)-module as a submodule of the finite free product module, by projection to successive coordinates over the discrete valuation ring. Reducing it modulo \(\pi\) and counting the residue layers shows \[
 [L_w:k_v]=e_{\mathfrak P} f_{\mathfrak P},\qquad
 \sum_{\mathfrak P\mid\mathfrak p}e_{\mathfrak P} f_{\mathfrak P}=[L:k].
\] In particular there is at least one prime above every prime. Both \(e\) and \(f\) multiply in towers, by restricting valuations and taking residue field degrees. The corresponding product over archimedean places after tensoring follows from the description by embeddings.

The local norm of \(x\in L_w^\times\) satisfies \[
 v(N_{L_w/k_v}x)=f_{\mathfrak P}\,w(x).
\] Indeed multiplication by an integral nonzero \(x\) on \(\mathcal O_w\) has image of index \((\mathrm N\mathfrak p)^{f_{\mathfrak P}w(x)}\). Over \(\mathcal O_v\) the index is the residue field size to the valuation of the determinant, by diagonal reduction using an entry of least order as pivot. Division gives the formula for arbitrary \(x\). Norms are continuous as determinants in a local basis, since powers of \(\pi\) on the lattice \(\mathcal O_w\) give a neighborhood basis. 

An idèle is a tuple of nonzero local elements, integral units at all but finitely many finite places. A neighborhood basis at one consists of products of local open neighborhoods of one, equal to the full unit group outside a finite set containing the archimedean places. At a finite place let \(\pi_v\) denote an element of valuation one. All sets of places denoted by \(S,T\) below are finite. Denote the multiplicative group of idèles of \(k\) by \(J_k\), and give \(C_k=J_k/k^\times\) the quotient topology for the diagonal embedding. On an idèle, the norm at \(v\) is the product of the local norms over \(v\). This gives a continuous homomorphism of restricted products because units go to units and only finitely many components are involved over each \(v\). It agrees with the ordinary norm on principal idèles by the product decomposition of \(L\otimes_k k_v\). The restriction of scalars inclusion of base idèles is the diagonal at the places above each \(v\). Multiplying the local tower identities over the places above each \(v\) gives \(N_{L/k}=N_{M/k}\circ N_{L/M}\) on idèles and on classes for every intermediate \(M\).

We say that a prime splits completely when all ramification indices and residue degrees above it are one. We call \(\mathfrak p\) unramified in \(L\) when all \(e_{\mathfrak P}=1\). This is equivalent to \(B/\mathfrak p B\) being reduced, since powers of order greater than one give nonzero nilpotents. Only finitely many primes ramify. Take an integral primitive element \(\theta\) of \(L/k\). The order \(R[\theta]\) has finite additive index in \(B\) because it is a full lattice. For \(D=[B:R[\theta]]\) we have \(DB\subset R[\theta]\), so the orders agree after localization away from \(D\). The monic minimal polynomial of \(\theta\) has coefficients in \(R\) by integrality of the conjugates. Outside the primes over this index and those dividing the nonzero discriminant of the polynomial, reduction gives the quotient by a polynomial with distinct roots, hence a product of fields. Here the discriminant is the product of squared differences of the roots, equivalently up to sign the determinant of multiplication by the derivative in the polynomial quotient. Indeed over a splitting field this determinant is \(\prod_i\prod_{j\ne i}(\theta_i-\theta_j)\) for the conjugates \(\theta_i\). The determinant description shows that reduction outside its prime divisors preserves separability.

\subsection{Decomposition groups and inertia}

Suppose now \(L/k\) is Galois, with group \(G\). The action on primes above \(\mathfrak p\) is transitive. Otherwise an integer of \(L\) chosen to be zero modulo one orbit and one modulo another would have relative norm both zero and one modulo \(\mathfrak p\), by multiplying its conjugates. Thus all indices \(e\) agree, as do the degrees \(f\). The stabilizer \(D_w\) has order \(ef\) and acts faithfully on \(L_w\) over \(k_v\), since its action preserves the valuation and extends by continuity. This is the degree just computed, so every embedding of \(L_w\) over \(k_v\) has image in \(L_w\). Thus the minimal polynomial of a primitive generator splits there and \(L_w/k_v\) is Galois with group \(D_w\). The ring of integers \(\mathcal O_w\) consists exactly of the elements integral over \(\mathcal O_v\). One direction follows from finite freeness, the other since a negative valuation would make the leading term of a monic equation have strictly smallest valuation. This also identifies the residue action intrinsically.

The homomorphism from \(D_w\) to automorphisms of the residue extension is onto. Lift the monic minimal polynomial of a residue field generator to a monic polynomial of degree \(f\) over \(\mathcal O_v\). All its residue roots lie in the upper residue field and are simple, so they lift to \(f\) roots in \(L_w\). Any such lift has degree at least \(f\) over \(k_v\), since a lower degree relation could be scaled to have integral coefficients with at least one unit and then reduced. The \(f\) lifts are therefore conjugate under \(D_w\), proving surjectivity. Its kernel \(I_w\), the inertia group, has order \(e\). At an unramified prime \(D_w\) is cyclic generated by the unique automorphism inducing the \(\mathrm N\mathfrak p\)-power map. This is the arithmetic Frobenius at \(w\). Changing \(w\) conjugates it, and in the abelian case it is independent of \(w\). A prime splits completely precisely when \(D_w\) is trivial.

For an intermediate field \(M=L^H\), the decomposition and inertia groups over \(M\) are \(D_w\cap H\) and \(I_w\cap H\), by definition. Hence at \(w|_M\) the index over \(k\) is \(|I_w|/|I_w\cap H|\) and the local degree is \(|D_w|/|D_w\cap H|\). In particular the prime \(w|_M\) has ramification index one over the base precisely when \(I_w\subset H\). If \(M/k\) is Galois, restriction maps \(D_w,I_w\) onto the corresponding groups, by the two order formulas and the inclusions from restriction. The Frobenius automorphisms restrict compatibly in an unramified tower with compatible choices of places, since they induce the prescribed residue powers. If a base field is enlarged with relative residue degree \(f'\), the Frobenius over the larger base acts on an original unramified Galois subextension as the \(f'\)-th power of its original Frobenius. Indeed the residue exponent becomes \((\mathrm N\mathfrak p)^{f'}\), and the original inertia is trivial. This applies even when the base enlargement ramifies. To see that unramifiedness persists, work in a common finite normal closure. The inertia group over the enlarged base is a subgroup of the original inertia and therefore fixes the original unramified field as well as the new base. This proves unramifiedness of the compositum over the new base. The same reasoning shows that a compositum of unramified fields is unramified over the original base.

If \(L/k\) is the splitting field of monic polynomials over \(k\) integral at \(v\) with separable reductions, its inertia fixes every root, since integral roots with the same reduction of a given simple root coincide by the lifting argument. This applies in particular to \(X^m-u\) for \(u\in k^\times\) with \(v(u)=0\) and residue characteristic prime to \(m\). In that situation all \(m\)-th roots of unity stay distinct on reduction, so the restriction of Frobenius to them is raising to \(\mathrm N\mathfrak p\). At archimedean places the stabilizer of a place is obtained by identifying conjugate embeddings. It is trivial unless a real place becomes complex, when the two embeddings differ by complex conjugation and the stabilizer has order two. In each case it equals the local Galois group.

\subsection{Residue maps and fixed cosets}

Let \(L/k\) be Galois and \(v\) an unramified finite place. A geometric residue map at \(v\) is a homomorphism \(B\to\overline{\kappa(v)}\) above the given residue map on \(R\). It corresponds to a prime \(w\mid v\) and an embedding of \(\kappa(w)\) into the algebraic closure over \(\kappa(v)\). The same maps result on inverting primes away from \(v\). The count is \([L:k]\), since each \(w\) contributes its residue degree. The stabilizer of a map under precomposition is \(I_w=1\). Thus the action is simply transitive. For a chosen map \(\omega\), denote its Frobenius by \(g\), so that \[
 \omega(gx)=\omega(x)^{\mathrm N v}\qquad (x\in B,\ \mathrm N v=|\mathcal O_k/v|).
\] The Frobenius of \(\omega\circ b\) for \(b\in G\) is \(b^{-1}gb\). Consequently uniform averaging over the maps gives the uniform distribution on the conjugacy class.

For \(M=L^H\), restrictions of \(\omega\circ b\) to \(\mathcal O_M\) depend only on \(bH\). Every residue map of \(M\) extends, by choosing a prime above it in \(L\) and extending the residue field embedding. The number of maps of \(M\) is \([M:k]=|G/H|\) by the degree formula and unramifiedness. Hence the coset parametrization is bijective. Raising values to the power \(\mathrm N v\) acts on the cosets by \(bH\mapsto gbH\). For every prime of \(M\) above \(v\) the embeddings of its residue field form a cycle whose length is its relative residue degree. In particular the number of fixed cosets is exactly the number of relative degree-one primes, as used in the prime series.

\subsection{Euler products}

Each nonzero prime ideal of \(R\) lies over a unique rational prime \(p\) by contraction. At most \([k:\mathbb Q]\) primes lie above \(p\), and each has norm \(p^f\) for some \(f\ge1\). Hence \(\sum_{\mathfrak p}(\mathrm N\mathfrak p)^{-\sigma}\) converges for \(\sigma>1\), with the same conclusion after inserting any fixed power of \(\log \mathrm N\mathfrak p\). Indeed for integers \(b\ge0\) and \(0<\delta<\sigma-1\) the exponential series gives \((\log x)^b\le b!\delta^{-b}x^\delta\) for \(x\ge1\), so comparison with the sum over integers suffices. For a multiplicative character \(\chi\) of the fractional ideals away from finitely many primes, with values of modulus one, use zero at the excluded primes and on integral ideals divisible by one of them. For \(\Re s>1\) the series \[
 \sum_{\mathfrak p}\sum_{j\ge1}
      \frac{\chi(\mathfrak p)^j}{j(\mathrm N\mathfrak p)^{js}}
\] converges absolutely and locally uniformly, as does its derivative. For \(|z|<1\) put \(D(z)=\sum_{j\ge1}z^j/j\). Since \(D^\prime(z)=(1-z)^{-1}\), the function \((1-z)\exp D(z)\) has derivative zero and value one at zero, hence is one by integration along radii. Thus exponentiation gives the product of factors \((1-\chi(\mathfrak p)(\mathrm N\mathfrak p)^{-s})^{-1}\), and the real part of the series is the logarithm of the modulus of this product. Expanding first over finite sets of primes gives precisely the sum over nonzero integral ideals supported there, by unique factorization. Absolute convergence follows by the same finite expansion with all coefficients equal to one and \(s\) replaced by its real part. Passing to the limit gives the ideal series and proves its nonvanishing there. In particular these conclusions apply to the Dedekind zeta function with no primes excluded.

\section{Reciprocity and existence}\label{sec:rec}

\subsection{The ray subgroups}\label{ss:ray}

Use the idèle class group \(C_k\) of Section~\ref{sec:algebra} and write \(j_v\colon k_v^\times\to J_k\) for insertion at \(v\) with ones elsewhere, also using \(j_v\) for its composite with projection to \(C_k\). For a modulus \(\mathfrak m=\mathfrak m_0\mathfrak m_\infty\) put \[
 D_{\mathfrak m}=\prod_{v\nmid\mathfrak m_0,\ v\ {\rm finite}}\mathcal O_v^\times
 \prod_{v\mid\mathfrak m_0}(1+\mathfrak p_v^{m_v})
 \prod_{v\in\mathfrak m_\infty}\mathbb R_{>0}
 \prod_{v\mid\infty,\ v\notin\mathfrak m_\infty}k_v^\times .
\] Here \(\mathfrak m_\infty\) is a set of real places and \(m_v=\operatorname{ord}_v\mathfrak m_0\) at finite places in the support. A bar denotes image in the idèle class group.

\begin{theorem}\label{thm:rec}

\begin{itemize}

\item
  For a finite abelian extension \(L/k\), the prescription \(\theta_{L/k}(j_v(\pi_v))=\operatorname{Frob}_v(L/k)\) at every finite unramified place extends uniquely to a continuous surjection \(\theta_{L/k}:C_k\to\operatorname{Gal}(L/k)\) killing the units at such places. Its kernel is \(N_{L/k}C_L\). The local multiplicative group maps onto the decomposition group at each place. At finite places the unit group maps onto inertia.
\item
  Every open subgroup \(U\subset C_k\) of finite index occurs as that kernel for a unique abelian extension inside a fixed algebraic closure. In particular the field for \(\overline D_{\mathfrak m}\) has Galois group the ray class group. At each finite \(v\nmid\mathfrak m_0\) the extension is unramified and the class of \(v\) acts by arithmetic Frobenius. As \(\mathfrak m\) varies these fields exhaust the maximal abelian extension.
\end{itemize}\end{theorem}

\subsection{Units and ideal counting}\label{ss:units}

Use one coordinate for each archimedean place. Put \(d=[k:\mathbb Q]\), \(d_v=1\) for a real place and \(d_v=2\) for a complex place. The absolute values here are the ordinary real or complex moduli. Let \(V=\prod_{v\mid\infty} k_v\), and write \(\mathcal N(x)=\prod_v|x_v|^{d_v}\). On points with nonzero coordinates define \[
 \ell(x)_v=d_v\log |x_v|,\qquad
 h(x)=\ell(x)-d^{-1}\log\mathcal N(x)\,(d_v)_v.
\] The image of \(h\) lies in the hyperplane \(H\) of coordinate sum zero.

A symmetric box made of real intervals and complex disks centered at zero with volume greater than \(2^d\) times a lattice covolume contains a nonzero lattice point. The boundary lies in finitely many lower-dimensional Lipschitz images by parametrizing each circle with \(\exp(i\theta)\) and bounding the other coordinates by intervals. Two distinct points of the half-sized copy have the same image modulo the lattice, by integrating the sum of its translates over a fundamental parallelepiped. Their difference works by convexity. Each disk contains a centered square of side its radius. Thus for \(r_1\) real places and any positive integer \(B\) with \(2^{r_1}B^d>2^d c_k\), taking all radii \(B(\mathrm N\mathfrak a)^{1/d}\) yields a nonzero \(\alpha\in\mathfrak a\). This gives an integral ideal \((\alpha)\mathfrak a^{-1}\) of norm at most \(B^d\). There are only finitely many such ideals since an additive subgroup of index \(j\) contains \(j\mathcal O_k\). This proves class-group finiteness.

The image of \(\mathcal O_k^\times\) under \(\ell\) is discrete, with finite kernel, since bounded archimedean coordinates meet the integer lattice in a finite set. Its kernel is the roots of unity, by finiteness of all powers of any element of the kernel. It is cyclic by Section~\ref{sec:algebra}. To prove cocompactness take \(t\in H\) and the box of radii \(B e^{t_v/d_v}\). Its volume is independent of \(t\) and can be made large enough for the integer lattice. For the resulting nonzero integer \(\alpha\), \[
 0\le \log |N_{k/\mathbb Q}\alpha|\le d\log B,\qquad
 -(d-d_v)\log B\le \ell(\alpha)_v-t_v\le d_v\log B.
\] The principal ideals that occur form a finite set. Dividing by one fixed generator for each leaves units whose logarithms stay within bounded distance of every point of \(H\). Thus the span is \(H\). A discrete subgroup spanning a real space is a full lattice, since the parallelepiped of a maximal independent subfamily contains only finitely many representatives. The representatives and the independent vectors generate, so integer diagonal reduction and finite index give a free basis of precisely this dimension (in rational coordinates relative to those vectors, clear a common denominator). It follows that the unit rank is \(\dim H\).

If \(S\) contains all archimedean places, write \(U_S\) for the elements of \(k^\times\) with zero valuations off \(S\). At a finite place use \(-v(x)\log \mathrm N v\) as log coordinate. The finite-place valuation image of \(U_S\) in \(\mathbb Z^{S_{\rm fin}}\) has finite index since any prime ideal has a principal positive power. The kernel is the ordinary unit group. Lift a basis of the valuation image to \(S\)-units. Their logarithms together with an ordinary logarithmic basis are independent by projection onto the finite coordinates and generate the image by subtraction. The full logarithms of \(U_S\) therefore form a lattice in the hyperplane of sum zero on \(S\), with the same torsion kernel and rank \(|S|-1\). This description is equivariant for field automorphisms stabilizing \(S\).

Let \(I^{\mathfrak m}\) denote the fractional ideals prime to \(\mathfrak m_0\). The ray group is the quotient of \(I^{\mathfrak m}\) by the principal ideals of elements congruent to \(1\) at the finite part and positive at the marked real places. Here congruence of \(\alpha\) means \(v(\alpha-1)\ge m_v\) for \(v\mid\mathfrak m_0\), taking \(v(0)=+\infty\). On the elements of \(k^\times\) of order zero at all \(v\mid\mathfrak m_0\), reduction and signs define a homomorphism to the finite group
\[
  \prod_{v\mid\mathfrak m_0}(\mathcal O_v/\mathfrak p_v^{m_v})^\times
  \times\{\pm1\}^{\mathfrak m_\infty}.
\]
The map \(\alpha\mapsto(\alpha)\) takes its kernel onto the principal ray subgroup. Thus this subgroup has finite index in the ordinary principal ideals prime to \(\mathfrak m_0\), which in turn have finite index in \(I^{\mathfrak m}\) by class-group finiteness. The finite ray group is naturally \[
        C(\mathfrak m_0,\mathfrak m_\infty)=C_k/\overline D_{\mathfrak m}.
\] Indeed weak approximation gives representatives with trivial prescribed residue and sign at the support after multiplying by a global element. The remaining valuations give the ideal. Changing such a representative multiplies this ideal by a principal ray ideal, and inserting local uniformizers gives the inverse. The inverse image in \(J_k\) of the kernel of any continuous finite quotient of \(C_k\) contains a basic neighborhood of one. At each exceptional finite place its neighborhood contains a sufficiently deep principal unit group. The positive real numbers and the nonzero complex numbers are divisible by every positive integer, so every homomorphism from either to a finite group is trivial by taking roots of order the size of the target. These observations give a modulus whose subgroup is in the kernel. Thus every open subgroup of finite index contains some \(\overline D_{\mathfrak m}\). In particular, a finite continuous quotient is generated by uniformizers away from any given finite set. Enlarge the modulus to include that set and use the ideal representatives just described.

Here is the counting estimate with its dependence on the ray class made explicit. For each class choose an integral ideal \(\mathfrak b\) coprime to the modulus in the inverse class. One can clear the denominators of a fractional representative by a totally positive algebraic integer in \(k\), chosen by congruences in \(\mathcal O_k\) and addition of a large positive rational integer in the congruence ideal. More precisely the multiplier lies in \(\mathcal O_k\), is \(1\) modulo \(\mathfrak m_0\) and is divisible by the prescribed denominator ideal prime to \(\mathfrak m_0\). The integral ideals counted in the given class are \((\alpha)\mathfrak b^{-1}\) for nonzero \(\alpha\in\mathfrak b\) with \(\alpha\equiv1\bmod\mathfrak m_0\) and \(\alpha\) positive at the marked places. The congruence selects one translate of \(\mathfrak b\mathfrak m_0\) by the Chinese remainder theorem. The equivalence on \(\alpha\) is multiplication by the subgroup \(\mathcal E_{\mathfrak m}\) of ordinary units satisfying the ray conditions. This subgroup has finite index by the residue and sign map, so its logarithms have full rank.

Let \(P\) be a half-open fundamental parallelepiped in \(H\) of \(\ell(\mathcal E_{\mathfrak m})\), and \(\Omega\) the region with \[
 0<\mathcal N(x)\le1,\qquad h(x)\in P,\qquad
 x_v>0\quad(v\in\mathfrak m_\infty).
\] This region is bounded and of positive volume. Its closure is covered, respecting the indicated signs, by the parametrizations \[
 x_v=r e^{t_v/d_v}\omega_v,\qquad
 0\le r\le1,\quad t\in\overline P,
\] with \(\omega_v\) a real sign or a complex phase. Away from the coordinate hyperplanes the inverse parameters are \(r=\mathcal N(x)^{1/d}\), \(t=h(x)\), and \(\omega_v=x_v/|x_v|\). Hence interior parameter values give interior points. As \(t\) is bounded, a vanishing coordinate in the closure forces \(r=0\). The boundary is contained in finitely many Lipschitz images of dimension at most \(d-1\), obtained at \(r=0,1\) or a face of \(\overline P\). For \(H=0\) take \(P=\{0\}\) with no faces. In linear face coordinates and angles \(\omega_v=\exp(i\theta_v)\), \(0\le\theta_v\le2\pi\), bounded partial derivatives give Lipschitz bounds by varying one coordinate at a time. A dilate by \(T\ge1\) therefore meets \(O(T^{d-1})\) lattice fundamental cells along its boundary. To see this, subdivide each bounded boundary parameter box into \(O(T^{d-1})\) boxes of diameter \(O(1/T)\). Each image after dilation has bounded diameter and meets boundedly many lattice cells since their translation vectors have bounded differences. Each cell of the translated lattice has one base point and volume equal to the covolume. All cells disjoint from the boundary give the same contribution to the count and to the volume divided by the covolume. Each boundary cell gives an error of at most one. Dilation by \(T\) preserves \(h\) and multiplies \(\mathcal N\) by \(T^d\). A unit \(u\in \mathcal E_{\mathfrak m}\) adds \(\ell(u)\) to \(h\), so \(P\) selects exactly one translate modulo the kernel, which acts freely on nonzero elements. With \(T=(X\mathrm N\mathfrak b)^{1/d}\) every ideal is counted exactly \(|\ker(\ell|_{\mathcal E_{\mathfrak m}})|\) times, and hence \[
 \#\{\mathfrak a\text{ integral in the chosen class}:\mathrm N\mathfrak a\le X\}
  =\frac{\operatorname{vol}\Omega}
  {c_k\mathrm N\mathfrak m_0\,|\ker(\ell|_{\mathcal E_{\mathfrak m}})|}X
  +O_{k,\mathfrak m,\mathfrak b}(X^{1-1/d}).
\] The leading constant is independent of the ray class. For any of the coefficient sequences in question with partial sums \(A(X)\), the identity
\[
 \sum_{j\le Y}a_j j^{-s}=A(Y)Y^{-s}+s\int_1^Y A(t)t^{-s-1}\,dt
\]
follows by summing \(j^{-s}=Y^{-s}+s\int_j^Y t^{-s-1}dt\). For \(s>1\) the boundary term tends to zero. For modulus \(1\) sum over all ideal classes and write the resulting count as \(A(X)=cX+E(X)\), where \(c>0\) and \(E(X)=O(X^{1-1/d})\). For \(\Re s>1\) summation by parts gives \[
 \zeta_k(s)=\frac{cs}{s-1}+s\int_1^\infty E(x)x^{-s-1}\,dx .
\] The integral converges locally uniformly for \(\Re s>1-1/d\), also after differentiation under the integral since powers of \(\log x\) are absorbed on smaller half-planes. Thus the zeta function has a simple pole at \(1\) and \(-\zeta_k'/\zeta_k\) has residue \(1\) there. In particular \(\log\zeta_k(s)=\log(1/(s-1))+O(1)\) as real \(s\downarrow1\). Indeed on any bounded interval the integral is a locally uniform limit of Riemann sums, splitting at integer jumps. On \(\Re s\ge 1-1/d+\delta\), \(\delta>0\), the tail without the prefactor is bounded by a constant times \(\int_Y^\infty x^{-1-\delta}dx=Y^{-\delta}/\delta\).

\subsection{The upper norm inequality}\label{ss:upper}

In this subsection all limits are along real \(s>1\). Put \(B(s)=\log(1/(s-1))\). The Euler product and the preceding count give \[
 \sum_{v\ \mathrm{finite}} (\mathrm N v)^{-s}=B(s)+O(1),
\] since all terms of degree at least two in the logarithm are bounded by a constant times \(\sum_v(\mathrm N v)^{-2}\). For any finite Galois extension \(L/k\) of degree \(n\) this proves \[
 \sum_{v\ {\rm split\ completely\ in}\ L}(\mathrm N v)^{-s}
 =\frac{B(s)}{n}+O(1).
 \tag{R1}\label{rec:1}
\] In fact the prime sum for \(L\) has bounded contribution from all other places since, away from ramification, their relative residue degrees are at least two. In particular in an abelian extension the Frobenius elements away from any finite set generate the whole group. Otherwise every retained prime would split completely in the fixed field of the generated subgroup, contradicting \eqref{rec:1} for its degree greater than one since finitely many terms contribute \(O(1)\). In a cyclic extension of nontrivial prime-power order, primes giving a generator can be found outside every finite set, since the nongenerators form a proper subgroup.

Let \(Q\) be any finite continuous quotient of \(C_k\), of order \(h\). Take a modulus through which it factors. Each nontrivial character \(\chi\) of \(Q\), extended to ideals prime to the modulus, has partial sums \(O(X^{1-1/d})\) by the equal leading constants and character orthogonality. Its ideal series \(L(s,\chi)\) is bounded as \(s\downarrow1\), by summation by parts. The Euler product is nonzero for \(s>1\) by absolute convergence. Thus \(\log |L(s,\chi)|\) is bounded above there near \(1\), with no need to assume nonvanishing at \(1\). Orthogonality applied to the logarithm series gives
\[
 h^{-1}\sum_{\chi}\log|L(s,\chi)|
 =\sum_{v\nmid\mathfrak m_0}\ \sum_{j\ge1:\,[v]^j=1}
     \frac{1}{j(\mathrm N v)^{js}},
\]
where \([v]\) is the uniformizer class in \(Q\) and only finite places occur. Keeping the terms with \(j=1\) and using the simple pole for the trivial character gives \[
 \sum_{\substack{v\nmid\mathfrak m_0\\\operatorname{im}_Q(j_v(\pi_v))=1}}
       (\mathrm N v)^{-s}\le h^{-1}B(s)+O(1).
 \tag{R2}\label{rec:2}
\] The finitely many Euler factors removed from the trivial character have nonzero finite limits at one.

For finite Galois \(L/k\), taking \(Q=C_k/N_{L/k}C_L\) gives \(h\le n\). Indeed the quotient is finite and continuous. At a finite place the local norm contains all \([L_w:k_v]\)-th powers of \(k_v^\times\), hence an open neighborhood of \(1\) by the local logarithm argument just below. At unramified finite places the local Galois group is cyclic by the residue calculation, and every unit is a norm of a unit as proved below. At real places positivity suffices and at complex places there is no restriction. At each \(v\) realize a prescribed component by a norm at one \(w\mid v\), setting all other components over \(v\) to one. The chosen preimages are units outside a finite set, hence form an idèle. Thus the global norm contains a ray subgroup, and \eqref{rec:1} and \eqref{rec:2} apply because a uniformizer at any split place is a norm. For the norm quotient, \eqref{rec:1} therefore gives \(B(s)/n\le B(s)/h+O(1)\). Dividing by \(B(s)\to\infty\) yields \(h\le n\).

\subsection{The cyclic lower inequality}\label{ss:lower}

Write a cyclic group of order \(n\) as \(G=\langle g\rangle\). For a \(G\)-module \(M\) in additive notation put \(T=g-1\), \(P=\sum_{i=0}^{n-1}g^i\) and \[
 H^+(M)=\ker T/PM,\qquad H^-(M)=\ker P/TM,\qquad
 h_G(M)=|H^+(M)|/|H^-(M)|.
\] Here \(h_G\) is used when both groups are finite, and \(TP=PT=0\) since \(g^n=1\). For \(0\to A\to B\to C\to0\), write \(d\) for the current differential and \(d'\) for the preceding one, alternating \(T,P\). A cycle \(c\in\ker d\) in \(C\) lifted to \(b\) yields the cycle \(db\in A\) in the next degree. Changing the lift adds a boundary, and changing \(c\) by a boundary can be lifted by adding a boundary. The connecting class vanishes exactly when subtracting a member of \(A\) makes \(b\) a cycle. A cycle of \(B\) projecting to \(d'c\) differs from the boundary of a lift of \(c\) by a cycle in \(A\). Finally a cycle in \(A\) which equals \(d'b\) in \(B\) is the connecting image of the projection of \(b\). These three tests in both parities prove exactness of the repeating sequence
\[
 H^+(A)\to H^+(B)\to H^+(C)\to H^-(A)\to H^-(B)\to H^-(C)\to H^+(A).
\] Each finite term has order the product of the orders of the incoming and outgoing images, so the products in alternating positions agree. Thus finiteness for two modules implies it for the third, and \(h_G\) multiplies in short exact sequences. For a finite module the quotient is \(1\) by the kernel-image formulas. Two lattices are commensurable if their intersection has finite index in both. Applying multiplicativity to the inclusions of this intersection gives equal quotients for commensurable invariant lattices whenever one quotient is defined.

For a permutation of \(b\) copies of a module \(M\) around a cycle, with \(g^b\) acting by the stabilizer action after the return, these two groups equal the corresponding groups for \(G_0=\langle g^b\rangle\) acting on \(M\). Indeed the invariants are determined by the first coordinate, and the coinvariants identify all copies with \(M/(g^b-1)M\) by transport to that coordinate. The norm from coinvariants to invariants has kernel \(H^-\) and cokernel \(H^+\). On a representative supported in the first coordinate with value \(x\), its first output coordinate is \(\sum_{j=0}^{n/b-1}g^{bj}x\), the stabilizer norm. For a transitive permutation lattice on \(G/G_0\) the quotient is therefore \(|G_0|\). For a regular module with trivial stabilizer both groups vanish.

For a cyclic field extension \(F/E\), every element \(u\) of norm \(1\) has the form \(g(b)/b\). To see this, set \(a_0=1\), \(a_i=\prod_{j=0}^{i-1}g^j(u^{-1})\) and \(b=\sum_{i=0}^{n-1} a_i g^i(x)\). Then \(g(b)=ub\), and some \(x\) gives \(b\ne0\). Distinct field embeddings are linearly independent as functions, since a shortest nonzero relation evaluated at \(xy\) minus one embedding of \(y\) times the relation at \(x\) gives a shorter relation upon choosing \(y\) to separate two terms. This proves \(H^-(F^\times)=0\).

Let \(F=L_w\), \(E=k_v\) for a finite place \(w\) over \(v\), with \(F/E\) cyclic of degree \(n\). Every \(E\)-automorphism preserves the integral closure of \(\mathcal O_E\), hence its unique maximal ideal and the valuation. We have \(h_G(F^\times)=n\). The valuation quotient \(\mathbb Z\) contributes \(n\). To see that the units contribute \(1\), let \(l\) be the residue characteristic. Write \(e=v_F(l)\), choose an integer \(a>e/(l-1)\) and put
\[
 \lambda(1+x)=\sum_{j\ge1}(-1)^{j-1}x^j/j\qquad (v_F(x)\ge a).
\]
Write \(\mathfrak p_F\) for the maximal ideal of \(\mathcal O_F\). For integers \(j\ne0\), \(v_F(j)=e v_l(j)\) since integers prime to \(l\) are units. By completeness and the minimum valuation inequality a series converges if only finitely many terms have valuation below each prescribed threshold, and regrouping preserves its sum. Since \(l^t\ge1+(l-1)t\), we have \(v_l(j)\le(j-1)/(l-1)\). The valuation of term \(j\) is at least \(v_F(x)+(j-1)(a-e/(l-1))\). Hence the series converges and agrees with \(x\) modulo \(\mathfrak p_F^{v_F(x)+1}\) for nonzero \(x\). The formal identity
\(\lambda((1+X)(1+Y))=\lambda(1+X)+\lambda(1+Y)\)
follows by differentiating in \(X\) and setting \(X=0\) for the constant of integration. In total degree \(j\) the denominators are integers of size at most \(j\) term by term before addition, so the same bound permits substitution and regrouping. Thus \(\lambda\) is an injective homomorphism. Given \(z\in\mathfrak p_F^a\), start at \(u_a=1\). If \(z-\lambda(u_b)\in\mathfrak p_F^b\), choose \(x_b\) representing this difference modulo \(\mathfrak p_F^{b+1}\) and take \(u_{b+1}=u_b(1+x_b)\). The sequence is Cauchy and converges to a preimage of \(z\) since the estimate gives \(v_F(\lambda(u)-\lambda(v))=v_F(u-v)\) on \(1+\mathfrak p_F^a\). The isomorphism commutes with field automorphisms preserving the valuation. For every positive integer \(m\) the \(m\)-th power map under this isomorphism sends level \(a\) onto level \(a+v_F(m)\), proving openness.

As an \(E[G]\)-module \(F\) is regular. Indeed after scalar extension from \(E\) to \(F\) the isomorphism
\[
 F\otimes_E F\longrightarrow\prod_{\sigma\in G}F,\qquad
 a\otimes b\longmapsto (a\sigma(b))_\sigma
\]
identifies the action on the second factor with the regular permutation action. An equivariant matrix of nonzero determinant already exists over \(E\), since the intertwining equations are linear over \(E\) and the determinant is a nonzero polynomial on their solution space, and \(E\) is infinite. Consequently the additive lattice \(\mathfrak p_F^a\) is commensurable in that representation with \(\mathcal O_E[G]\), whose quotient is \(1\). Both are full \(\mathcal O_E\)-lattices. Clearing denominators in each change of basis by a power of a base uniformizer puts that multiple of either lattice inside the other. Such multiples have finite index by the residue layer count. The unit quotient modulo \(1+\mathfrak p_F^a\) is finite. This proves the assertion, including \[
 [E^\times:N_{F/E}F^\times]=n.
 \tag{R3}\label{rec:3}
\] In the unramified case the norm subgroup lies in the subgroup of elements of valuation in \(n\mathbb Z\). Both have index \(n\), hence coincide. A preimage of a unit then has valuation zero by the norm formula. In this unramified case \(H^-(\mathcal O_F^\times)=0\) as well since in \(u=g(b)/b\) the valuation of \(b\) can be removed by a base uniformizer. At archimedean places \eqref{rec:3} follows directly from the positive-real norm of \(\mathbb C/\mathbb R\).

Now take a cyclic extension \(L/k\) of degree \(n\). Choose \(S\) containing the infinite places, the ramified places and primes below the prime factors of integral ideals representing generators of the ideal class group of \(L\). If \(S_L\) denotes the places over \(S\), every idèle class of \(L\) has a representative in \[
 J_{L,S_L}=\prod_{w\in S_L}L_w^\times
             \prod_{w\notin S_L}\mathcal O_w^\times .
\] Indeed the associated ideal becomes principal after adjustment at \(S_L\). The kernel is the diagonal \(U_{S_L}\). Here \(G_w\) denotes the stabilizer of the place \(w\). By the cycle calculation and \eqref{rec:3}, \[
 h_G(J_{L,S_L})=\prod_{v\in S} |G_w|,\qquad
 h_G(U_{S_L})=n^{-1}\prod_{v\in S}|G_w|,
\] where one \(w\) is chosen over each \(v\). For the first equality the remaining infinite product contributes trivial groups by coordinatewise solvability. For the second, the unit logarithm representation, modulo finite torsion, is over \(\mathbb R\) the sum-zero subspace of the permutation representation on \(S_L\). Apply the preceding linear equations argument to
\[
 (U_{S_L}/\mathrm{torsion})\otimes_{\mathbb Z}\mathbb Q
 \quad\text{and}\quad
 \ker\big(\mathbb Q[S_L]\xrightarrow{\sum}\mathbb Q\big).
\]
The real isomorphism thus ensures an invertible rational intertwiner. After transport by this map the integral lattices are commensurable by clearing denominators in both directions. The sum map identifies the quotient of \(\mathbb Z[S_L]\) by its sum-zero lattice with \(\mathbb Z\) with trivial action, whose \(h_G\) is \(n\). Thus \(h_G(C_L)=n\). Finally \(C_L^G=C_k\) under the natural injection. If the class of \(x\) is invariant, \(g(x)/x\in L^\times\) has norm one, so adjusting by a field element makes \(x\) invariant. A fixed idèle is a base idèle by the corresponding local assertions, and a principal fixed idèle comes from \(k^\times\). For \(w\mid v\) group the factors in \(\prod_{\sigma\in G}\sigma(x_{\sigma^{-1}w})\) by \(w'=\sigma^{-1}w\). For fixed \(w'\) the maps are the local Galois group at \(w'\) followed by one transport to \(w\). The result is therefore the diagonal image of \(\prod_{w'\mid v}N_{L_{w'}/k_v}(x_{w'})\). Thus \(P\) on classes is the idèle norm. The lower bound \(|H^+(C_L)|\ge n\) and Section~\ref{ss:upper} give \[
 [C_k:N_{L/k}C_L]=[L:k]\qquad(L/k\ {\rm cyclic}).
 \tag{R4}\label{rec:4}
\]

\subsection{Two primes in a common auxiliary field}\label{ss:two}

Let \(E\) be a field of characteristic zero containing \(\mu_M\). Character counts and orthogonality for finite abelian groups of exponent dividing \(M\) hold with values in \(E\), by the cyclic factor calculation and the same geometric sums as in Section~\ref{sec:algebra}. For a finite subgroup \(B\) of \(E^\times/E^{\times M}\), adjoining \(M\)-th roots of representatives gives a Galois extension \(W/E\) with pairing \[
 \operatorname{Gal}(W/E)\times B\longrightarrow\mu_M,\qquad
 (g,[a])\longmapsto g(\sqrt[M]{a})/\sqrt[M]{a}.
 \tag{R5}\label{rec:5}
\] This is well-defined and multiplicative on both sides. It separates the automorphisms because the chosen roots generate and separates the classes by the fixed-field property. The Galois group thus embeds in the character group of \(B\), so it is abelian of exponent dividing \(M\). The pairing also embeds \(B\) in the character group of \(\operatorname{Gal}(W/E)\). Each finite abelian group of exponent dividing \(M\) has as many characters into \(\mu_M\) as elements. Hence \([W:E]=|B|\).

Conversely, let \(W/E\) be a finite abelian extension with \(G=\operatorname{Gal}(W/E)\) of exponent dividing \(M\). For each character \(\chi:G\to\mu_M\) put
\[
 e_\chi=|G|^{-1}\sum_{g\in G}\chi(g)^{-1}g.
\]
Changing the summation variable gives \(h e_\chi=\chi(h)e_\chi\) for \(h\in G\), so \(y^M\in E^\times\) for every nonzero \(y\) in the image of \(e_\chi\). By character orthogonality \(\sum_\chi e_\chi=1\). Choose an \(E\)-basis of \(W\) from these images and let \(B\) be generated by the classes of the \(M\)-th powers of the basis vectors. Adjoining roots of representatives of \(B\) recovers \(W\), since all choices of each root differ by factors in \(\mu_M\).

Let \(L/k\) be cyclic of order \(n=p^a\), \(a\ge1\). Let \(v_1,v_2\) be finite unramified places of distinct rational characteristics \(r_1,r_2\), with \(q_i=\mathrm N v_i=r_i^{f_i}\) and \(g_i=\operatorname{Frob}_{v_i}(L/k)\). Assume \(g_1\) generates. We will construct a finite abelian \(H/k\) with both \(v_i\) split completely, \(H\cap L=k\), and \[
 LH\ \subset H(\mu_m),\qquad \gcd(m,r_1r_2)=1 .
 \tag{R6}\label{rec:6}
\]

Take \(M=p^b\), \(b\ge a+1+\max_i v_p(f_i)\), and \(E=\mathbb Q(\mu_M)\). In \(E^\times/E^{\times M}\) a relation \[
                    q_1^{u_1}q_2^{u_2}\in E^{\times M}
 \tag{R7}\label{rec:7}
\] forces \(n\mid u_i\) for each \(i\). For \(r_i\ne p\), taking valuations gives \(p^b\mid f_i u_i\), hence \(p^a\mid u_i\), since \(X^M-1\) has simple reduction there and \(E\) is unramified by Section~\ref{sec:algebra}. If \(r_i=p\), remove the other factor by its already proved divisibility \(M\mid f_j u_j\). Put \(c=f_i u_i\), excluding the trivial case \(c=0\). Since \(p^c\in E^{\times M}\) and \(\mu_M\subset E\), the positive real root \(p^{c/M}\) lies in \(E\). The reduced denominator of \(c/M\) is \(p^t\), where \(t=\max(0,b-v_p(c))\). Bézout's identity then gives \(p^{1/p^t}\in E\). For odd \(p\) the real field \(\mathbb Q(p^{1/p})\) is nonnormal, and for \(p=2\) the same holds for \(\mathbb Q(2^{1/4})\). The defining polynomials \(X^p-p\) and \(X^4-2\) are irreducible and have nonreal roots. A proper factorization would yield monic integral factors by integrality of the roots and rationality of the coefficients. Reduction modulo the relevant prime would make each such factor a monomial, giving an impossible square divisor of the constant term. Such fields cannot lie in the abelian field \(E\). Thus \(p^{b-1}\mid c\) in either case, proving the claim.

By \eqref{rec:1}, choose finitely many unramified primes of \(E\) away from \(p,r_1,r_2\) whose Frobenius elements generate \(\operatorname{Gal}(E(\sqrt[M]{q_1},\sqrt[M]{q_2})/E)\). Let \(m\) be the product of the distinct rational primes below them. A rational congruence modulo \(m\) holds in the residue field of each chosen prime, regardless of its residue degree. We obtain \[
 q_1^{u_1}q_2^{u_2}\equiv1\pmod m
 \quad\Longrightarrow\quad n\mid u_1,\ n\mid u_2 .
 \tag{R8}\label{rec:8}
\] For each chosen prime an \(M\)-th root of the product is a unit and reduces to an \(M\)-th root of unity. Those roots are already in the base residue field and are distinct. Frobenius fixes the reduction and its ratio in \eqref{rec:5} is therefore \(1\) in characteristic zero. This gives \eqref{rec:7} and hence \eqref{rec:8}. Negative exponents are allowed throughout.

Put \(F=Lk(\mu_m)\). Its Galois group over \(k\) embeds by restriction into \(\operatorname{Gal}(L/k)\times(\mathbb Z/m)^\times\). The two Frobenius elements in this product are \((g_i,q_i)\). Let \(D\) be the subgroup they generate and set \(H=F^D\). The two places split in \(H\), since their Frobenius restrictions there are trivial. The first projection of \(D\) is surjective since \(g_1\) generates, and the second is injective by \eqref{rec:8}. The first projection gives \(H\cap L=k\). The kernel of the second is \(\operatorname{Gal}(F/H(\mu_m))\), so \(H(\mu_m)=F\). This proves \eqref{rec:6}.

\subsection{Arithmetic Frobenius and global norms}\label{ss:norm}

Let \(H\subseteq P\subseteq H(\mu_m)\). Use the modulus with finite part \(\mathfrak m_0=m\mathcal O_H\) and all real places of \(H\). For each fractional ideal prime to \(\mathfrak m_0\), multiply the Frobenius elements of its prime factors with their respective exponents. The result acts on \(\mu_m\) by raising to the ideal norm, with denominators interpreted modulo \(m\). Restrict this action to \(P\). A principal ideal generated by an element congruent to \(1\) modulo \(m\) and positive at all real places has absolute norm congruent to \(1\) modulo \(m\). Indeed at each \(l\mid m\) the multiplication matrix on \(\mathcal O_H\otimes\mathbb Z_l\) is the identity modulo \(l^{v_l(m)}\). The sign condition makes the determinant positive. Thus the prescription factors through the ray quotient from Section~\ref{ss:units} and defines a homomorphism \(C_H\to\operatorname{Gal}(P/H)\). By \eqref{rec:1} it is surjective. It kills \(N_{P/H}C_P\), since the uniformizers away from \(m\) map under the norm to the appropriate residue-degree powers up to units, and these powers kill Frobenius. Checking away from \(m\) suffices by the generation assertion in Section~\ref{ss:units} applied to the composite homomorphism. The upper inequality of Section~\ref{ss:upper} now makes the kernel exactly \(N_{P/H}C_P\).

For cyclic \(L/k\) of order \(n=p^a\), denote the class of \(j_v(\pi_v)\) in \(C_k/N_{L/k}C_L\) by \(c_v\) at each unramified finite \(v\). This is independent of the uniformizer. Choose \(v_1\) with generating \(g_1\) by \eqref{rec:1}. Suppose \(g_2=g_1^e\) at another unramified place of distinct rational characteristic. Use \eqref{rec:6} and places \(w_i\mid v_i\) of \(H\). Restriction identifies \(\operatorname{Gal}(LH/H)\) with \(\operatorname{Gal}(L/k)\) and sends the two Frobenii to \(g_i\). Write \(c'_w\) for the corresponding uniformizer class in \(C_H/N_{LH/H}C_{LH}\). The cyclotomic result gives \(c'_{w_2}=(c'_{w_1})^e\). Taking norms to \(k\) gives \[
                       c_{v_2}=c_{v_1}^e
 \tag{R9}\label{rec:9}
\] since \(w_i/v_i\) have degree one and \(N_{H/k}N_{LH/H}=N_{L/k}N_{LH/L}\). If the rational characteristics agree, choose a third place of distinct characteristic and generating Frobenius. Apply the same relation first to \(v_1\) and the third place, then to the third place and \(v_2\). For any base idèle \(x\) viewed diagonally over \(L\), its norm is \(x^n\), since the sum of local degrees above each place is \(n\). Thus the exponents in the comparison may be reduced modulo \(n\). This proves \eqref{rec:9} in every case.

These \(c_v\) generate by Section~\ref{ss:units}. By \eqref{rec:4} the single generator \(c_{v_1}\) thus has order exactly \(n\). Mapping it to \(g_1\) proves the reciprocity assertion for cyclic prime-power extensions. For a general abelian \(L/k\), use the cyclic prime-power factors of its Galois group and the corresponding subextensions. Their maps give a map to the whole group with the correct unramified Frobenii, and it is onto by \eqref{rec:1}. Norm transitivity gives inclusion of the full norm subgroup in its kernel. The upper inequality proves equality. Uniqueness follows by generation away from a finite set.

We will use three consequences, all obtained by checking the Frobenius prescription on uniformizers away from finitely many places and applying Section~\ref{ss:units}.

\begin{enumerate}

\item
  Restriction to any intermediate field corresponds to composition with its quotient on the Galois group.
\item
  For any finite extension \(k'/k\) in the closure, \[
  \theta_{L/k}\circ N_{k'/k}
     =\operatorname{res}_{L}\circ\theta_{Lk'/k'} .
  \tag{R10}\label{rec:10}
  \] Indeed, away from the ramified places, Frobenius at \(w\mid v\) restricts to the \(f(w/v)\)-th power of Frobenius at \(v\). Since \(v(N_{k'_w/k_v}\pi_w)=f(w/v)\), both sides give this power on \(j_w(\pi_w)\).
\item
  Transport of fields by an automorphism transports the reciprocity maps by conjugation.
\end{enumerate}

The kernel determines the extension uniquely. For two abelian extensions, pass to their abelian compositum. Surjectivity there and property 1 identify equal kernels with equal fixing subgroups.

\subsection{The quotient of prime exponent}\label{ss:expo}

Assume that \(k\) contains \(\mu_p\), for a prime \(p\). Let \(S\) include all archimedean places, those over \(p\), and finite primes whose classes generate the ideal class group. Put \(s=|S|\), \[
 L_S=k(\sqrt[p]{U_S}),\qquad
 B_S=\prod_{v\in S}k_v^{\times p}\prod_{v\notin S}\mathcal O_v^\times,\qquad
 A_v=k_v^\times/k_v^{\times p}.
\] By Section~\ref{ss:units} and \eqref{rec:5}, \(L_S/k\) is elementary abelian of order \(p^s\). Indeed \(U_S\cap k^{\times p}=U_S^p\), and the torsion in \(U_S\) contributes a factor \(p\). The extension is unramified outside \(S\) by lifting the distinct roots of the unit polynomials \(X^p-u\) over finite residue extensions.

Put
\[
 J_{k,S}=\prod_{v\in S} k_v^\times\prod_{v\notin S}\mathcal O_v^\times .
\]
The class generators in \(S\) allow any ideal to be made principal by adjustment at \(S\), so \(J_k=k^\times J_{k,S}\) and \(k^\times\cap J_{k,S}=U_S\).

The diagonal map \(U_S/U_S^p\to\prod_{v\in S}A_v\) is injective. If \(u\) is locally a \(p\)-th power there, \(k(\sqrt[p]{u})\) is split at \(S\) and unramified elsewhere. Its norm group contains the image of \(J_{k,S}\), which is all of \(C_k\). Hence the extension is trivial by \eqref{rec:4}.

For a finite place, \[
                  |A_v|=p^2 |p|_v^{-1},
        \qquad |p|_v=(\mathrm N v)^{-v(p)} .
\] The valuation contributes \(p\). On a deep subgroup \(W=1+\mathfrak p_v^a\), the power map has index \(|p|_v^{-1}\) by the logarithm and has trivial kernel. On the whole unit group its kernel has size \(p\). In detail the cosets of \(W\) map onto the cosets of \(W^p\) inside the \(p\)-th powers of units with fibres of size \(p\), giving the stated formula. At a complex place the quotient is trivial and at a real place \(p=2\) and the quotient has size \(2\). These are also \(p^2/|p|_v\) with \(|p|_v=p^{d_v}\). The product formula now gives \(\prod_{v\in S}|A_v|=p^{2s}\). Consequently \[
 C_k/\overline B_S
  \cong \bigg(\prod_{v\in S} A_v\bigg)/(U_S/U_S^p)
  \xrightarrow{\ \sim\ }\operatorname{Gal}(L_S/k).
 \tag{R11}\label{rec:11}
\] For the first identification, \(J_{k,S}/B_S=\prod_{v\in S}A_v\) maps onto \(C_k/\overline B_S\) with kernel the diagonal image of \(U_S/U_S^p\). The second arrow is induced by reciprocity, since \(B_S\) is killed by exponent and unramifiedness. Surjectivity and the two equal orders prove the assertion.

Any open subgroup \(U\subset C_k\) with finite quotient of exponent dividing \(p\) contains \(\overline B_S\) for \(S\) sufficiently large. By \eqref{rec:11} and restriction to the field fixed by its image, \(U\) is realized. This argument also describes the complete kernel of the local product in \eqref{rec:11}.

\subsection{Descent and existence}\label{ss:descent}

The following descent step needs only a cyclic base change \(k'/k\). Suppose \(U\subset C_k\) is open of finite index and \(U'=N_{k'/k}^{-1}U\) is realized by an abelian extension \(P/k'\). The subgroup \(U'\) is stable under \(\operatorname{Gal}(k'/k)\). By conjugation and uniqueness in Section~\ref{ss:norm}, \(P/k\) is Galois. Its subgroup \(\operatorname{Gal}(P/k')\) is central, because conjugation on it agrees with the action on \(C_{k'}/U'\), and that quotient embeds via the norm into \(C_k/U\) with trivial action. Since the quotient \(\operatorname{Gal}(k'/k)\) is cyclic, the whole group is abelian. In fact it is generated by the central subgroup and one lift of a generator. Norm transitivity gives \[
        \ker\theta_{P/k}=N_{P/k}C_P=N_{k'/k}U'\subset U .
\] The field fixed by \(\theta_{P/k}(U)\) now realizes \(U\).

For any number field \(k\), an index-\(p\) open subgroup is realized by applying Section~\ref{ss:expo} over \(k'=k(\mu_p)\) to its norm preimage and descending. This base extension is cyclic since its group embeds in the multiplicative group of \(\mathbb F_p\). For general \(U\), induct simultaneously over all number fields on the finite index, starting with \(C_k\) itself. Choose a subgroup \(U_1\supset U\) of prime index \(p\), using a simple quotient of \(C_k/U\), and let \(k'/k\) realize \(U_1\). It is cyclic of degree \(p\). The preimage of \(U\) under \(N_{k'/k}\) has index \([U_1:U]=[C_k:U]/p\), by the norm-kernel identity. It is realized by induction, so cyclic descent proves existence for \(U\).

\subsection{Local images and inertia}\label{ss:local}

For \(L/k\) abelian, the image of \(j_v(k_v^\times)\) lies in the decomposition group \(D_v(L/k)\), since \(v\) splits completely in its fixed field and all local elements there are norms. At a finite place the image of units similarly lies in the inertia group \(I_v(L/k)\), by passing to the unramified quotient. We prove both equalities to justify conductor tests even at primes dividing the degree.

First assume \(\mu_p\subset k\). Fix a place \(v\) and a set \(T\) as in Section~\ref{ss:expo} containing it. There are only finitely many cyclic degree-\(p\) extensions of \(k\) unramified outside \(T\), and all lie in \(L_T\). Indeed write one as \(k(\sqrt[p]{a})\) using \eqref{rec:5}. At every \(w\notin T\), unramifiedness implies \(p\mid w(a)\), by extending the valuation to the chosen root. The ideal with outside valuations \(w(a)/p\) can be made principal by adjustment at the class generators in \(T\). Dividing by the \(p\)-th power of a generator replaces \(a\) by a \(T\)-unit. This also shows the assertion for elementary abelian extensions by considering their cyclic quotients.

For each of those nontrivial cyclic extensions choose by \eqref{rec:1} a nonsplit prime outside \(T\). Enlarge \(T\) to \(S\) by adjoining the chosen primes. In \eqref{rec:11} the single factor \(A_v\) injects into the Galois group. Indeed a diagonal \(S\)-unit \(u\) supported only at that factor modulo local \(p\)-th powers would give an extension \(k(\sqrt[p]{u})\) split at all of \(S\setminus\{v\}\) and unramified outside \(S\). This extension is unramified outside \(T\) and split at all the chosen primes, hence trivial. The completion of \(L_S\) above \(v\) is generated over \(k_v\) by \(p\)-th roots of the images of \(U_S\). The images of the units represent a subgroup of \(A_v\), so \eqref{rec:5} over \(k_v\) gives \(|D_v(L_S/k)|\le |A_v|\). The inclusion of \(A_v\) thus proves surjectivity onto this decomposition group.

Now take any cyclic degree-\(p\) extension of \(k\), first enlarging \(T\) to contain its ramified places. Projection from \(L_S\) proves that \(j_v(k_v^\times)\) maps onto its decomposition group. Indeed restriction of decomposition groups is onto, since two primes extending the same place of the intermediate field are conjugate over that field. If \(v\) is finite and ramified, the local degree is \(p\) and the residue degree is \(1\). The kernel on \(k_v^\times\) has index \(p\) by surjectivity. The local norms lie in this kernel and have index \(p\) by \eqref{rec:3}, so the two groups coincide. These norms attain every valuation, so the local unit group has full image. This proves the required inertia equality for cyclic degree \(p\).

For cyclic degree \(p\) over arbitrary \(k\) pass to \(k'=k(\mu_p)\). The local base-change degree is prime to \(p\). A nontrivial local degree \(p\) remains \(p\) after base change by the tower degree formula. A ramification index \(p\) also remains \(p\) by multiplicativity. The extension group after base change restricts isomorphically to the original cyclic group. Equation \eqref{rec:10}, and the fact that local norms take units to units, imply the same surjectivities over \(k\).

For a general abelian extension \(L/k\), take \(B=D_v\) or \(I_v\), put \(k'=L^B\), and choose \(w\mid v\) in \(k'\). With \(B\) viewed as a subgroup of \(\operatorname{Gal}(L/k)\), \eqref{rec:10} gives
\[
 \theta_{L/k'}(j_w x)=\theta_{L/k}(j_v N_{k'_w/k_v}x)
 \qquad(x\in k'_w{}^\times).
\]
Over \(k'\) the decomposition and inertia groups are the intersections of the original groups with \(B\), by their local definitions. They map onto the corresponding groups in every quotient of \(B\). For \(B=D_v\), if the image of \(k_v^\times\) were proper in \(B\), choose a prime order quotient of \(B\) killing it. The local degree in this quotient is the full prime degree, yet the formula kills the image of \(k'_w{}^\times\) there. This contradicts the cyclic case. For \(B=I_v\) at a finite place, a prime order quotient killing the unit image would be totally ramified. Since norms preserve units, the formula would kill all base units in that quotient, again contradicting the cyclic case.

\subsection{Ray fields}\label{ss:rayfields}

Take \(U=\overline D_{\mathfrak m}\) in Section~\ref{ss:descent}. By Section~\ref{ss:local} every finite prime away from \(\mathfrak m_0\) is unramified and every unmarked real place remains real. Under Section~\ref{ss:units} and Section~\ref{ss:norm} the Galois action of the ideal class of \(v\nmid\mathfrak m_0\) is the \(\mathrm N v\)-power map on the residue field. More generally, an abelian extension is a subfield precisely when its local reciprocity maps kill the groups appearing in \(D_{\mathfrak m}\). This follows by applying the kernel criterion in the abelian compositum. In testing that criterion on a product of unit groups one may use finite subproducts, since the maps are continuous with finite targets. For a finite place set \(U_v^{(0)}=\mathcal O_v^\times\) and \(U_v^{(j)}=1+\mathfrak p_v^j\) for \(j\ge1\). The least \(j\) for which \(j_v(U_v^{(j)})\) is killed exists by openness and is zero off a finite set. Mark exactly the real places where the sign has nontrivial image. These local exponents and signs give the least modulus, since they are necessary separately and suffice jointly by continuity and density of the tuples supported at finitely many places.

Write \(k(\mathfrak m_0,\mathfrak m_\infty)\) for the resulting field. For nested moduli the class map is onto, since it is the natural quotient on \(C_k\), and it agrees with restriction by the first property following \eqref{rec:9}. Every finite abelian extension occurs inside a ray field by openness. This proves Theorem~\ref{thm:rec}.

\section{The prime sum at one modulus}\label{sec:finite}

\subsection{The arithmetic data}
Fix a nonzero integral ideal \(\mathfrak f\) of \(O=\mathcal O_K\). Keep all the real places \(I\) at this stage. Put
\[
 C=C(\mathfrak f,I),\qquad n=4|C|,\qquad
 \zeta=\exp(2\pi i/n),\qquad E=K(\zeta),\qquad
 \Gamma=\operatorname{Gal}(E/K).
\]
The group \(C\) is computed by ideal congruences and signs. The field \(E\) splits \(X^n-1\) and its automorphisms over \(K\) act by powers on \(\zeta\), so \(\Gamma\) is abelian.

Choose finitely many integral ideals representing generators of the ordinary ideal class group of \(E\). Let \(S\) consist of the archimedean places of \(K\), the primes dividing \(n\mathfrak f\) and the primes below the prime factors of these representatives. Write \(S_E\) for the places over \(S\), put \(r=|S_E|\), and let \(\mathcal O_{E,S_E}\) be the ring of elements of \(E\) integral outside \(S_E\). Every fractional ideal of \(E\) agrees with a principal ideal outside \(S_E\), by multiplying it by suitable powers of the representatives. Write \(w\) for the order of the roots of unity in \(E\). Choose generators \(u_0,\ldots,u_{r-1}\) of the unit group \(\mathcal O_{E,S_E}^\times\), with \(u_0=\exp(2\pi i/w)\) and the others a basis modulo torsion. As \(n\mid w\) and \(n\ge4\), we have \(\Re u_0\ge0\). Multiply each free generator by \(-1\) if necessary to obtain \(\Re u_i\ge0\) in the chosen embedding. Since \(S_E\) is stable under \(\Gamma\), the rules
\[
 \sigma(u_i)=\prod_{j=0}^{r-1}u_j^{M_{\sigma,ij}},
 \qquad 0\le M_{\sigma,i0}<w
\]
determine integral matrices \(M_\sigma\) uniquely. Put
\[
 D=|\Gamma|n^r,\qquad \mathcal A=(\mathbb Z/D\mathbb Z)^\times,
 \qquad \Lambda=\Gamma\times(\mathbb Z/n\mathbb Z)^r.
\]
Use positive representatives up to \(D\) for \(\mathcal A\). Elements \(\lambda=(\sigma,b)\) of \(\Lambda\) will label terms in a finite sum.

Choose positive integers \(b_i'\) clearing the denominators of \(u_i\), and integers \(H_i\ge1\) bounding the absolute values of the images of \(u_i\) under every embedding of \(E\) in \(\mathbb C\). Set
\begin{equation}\label{fin:t}
 B=\prod_{i=0}^{r-1}(b_i')^{n-1},\qquad
 U=DB\prod_{i=0}^{r-1}H_i,\qquad
 T_*=2+U^{dD},\qquad d=[K:\mathbb Q].
\end{equation}
The next section gives finite algorithms for all these choices. We fix the outputs once for each \(\mathfrak f\).

\subsection{A rational sum}
For \(u\ne0\) with \(\Re u\ge0\) and a positive integer \(q\) put
\[
 h_u(x)=\frac{u(1-x)^{n-2}}{x^n+u(1-x)^n},\quad
 S_q(u)=\frac1q\sum_{k=0}^{q-1}h_u(k/q),\quad
 B_q(u)=\frac{S_q(u)}{S_q(1)}.
\]
In particular \(B_q(u)\in\mathbb Q(u)\) for algebraic \(u\).

\begin{lemma}\label{fin:root}
Write \(\alpha=u^{1/n}\) for the root of argument \(\arg(u)/n\), where \(-\pi/2\le\arg(u)\le\pi/2\). With
\[
 m_u=\min(1,|u|),\qquad M_u=\max(1,|u|),\qquad
 h_u^*=2^nM_u/m_u,\qquad L_u=2n(h_u^*)^2,
\]
one has
\[
 |B_q(u)|\le4h_u^*,\qquad
 |B_q(u)-\alpha|\le 2(L_u+M_uL_1)/q .
\]
\end{lemma}

\begin{proof}
On \([0,1]\) the denominator has modulus at least
\(\max(x^n,|u|(1-x)^n)\ge 2^{-n}m_u\) since the cross term in the squared modulus has the sign of \(\Re u\). Its derivative has modulus at most \(nM_u\), since \(x^{n-1}+(1-x)^{n-1}\le1\). The numerator and its derivative have moduli at most \(M_u\) and \((n-2)M_u\). The quotient rule gives \(|h_u|\le h_u^*\) and \(|h'_u|\le L_u\). Integrating \(L_u(x-k/q)\) on each interval \([k/q,(k+1)/q]\) bounds the error of \(S_q(u)\) by \(L_u/(2q)\).

The substitution \(t=x/(1-x)\) gives
\[
 J(u)=\int_0^1 h_u(x)\,dx
     =\int_0^\infty G(u,t)\,dt,\qquad G(u,t)=\frac{u}{t^n+u}.
\]
On the segment \(z=1+v(u-1)\), \(0\le v\le1\), the modulus of \(z\) has positive minimum and \(\Re z\ge0\). Both \(G(z,t)\) and its derivative in \(v\) are bounded by a constant times \((1+t^n)^{-1}\), using \(|t^n+z|\ge\max(t^n,|z|)\). Thus the integrals of the derivatives converge uniformly as the upper endpoint tends to infinity. From \(t\partial_tG=-nz\partial_zG\) and \(tG\to0\) at both ends, integration by parts gives
\[
 nz\frac{d}{dv}J(z)=\frac{dz}{dv}J(z).
\]
Consequently \(J(z)^n/z\) is constant. The quotient \(J(z)/J(1)\) starts at \(1\) and varies continuously among the \(n\)-th roots of \(z\). Its ratio to the root with argument \(\arg(z)/n\) is continuous with values in a finite set, hence constant. This proves \(J(u)=\alpha J(1)\).

For \(x\le1/2\) the denominator of \(h_1(x)\) is at most \(2(1-x)^n\), so \(h_1(x)\ge1/2\) there. At least half of the sample points lie there and all terms are positive. Hence \(S_q(1)\ge1/4\). Dividing \(S_q(u)\) and \(S_q(u)-\alpha S_q(1)\) by \(S_q(1)\) and using \(|\alpha|\le M_u\) proves the two bounds.
\end{proof}

\subsection{Simultaneous residue labels}
For a prime \(\mathfrak p\notin S\) write \(q=\mathrm N\mathfrak p\) and \(\kappa=\mathcal O_K/\mathfrak p\). Let \(\Omega_{\mathfrak p}\) consist of pairs \(\omega=(\tau,y)\), where \(\tau\) is a homomorphism from \(\mathcal O_{E,S_E}\) into \(\overline\kappa\) extending reduction on \(O\), and \(y=(y_i)_{0\le i<r}\) satisfies \(y_i^n=\tau(u_i)\). All entries are nonzero. The polynomial \(X^n-1\) has distinct roots modulo \(\mathfrak p\), so \(E/K\) is unramified here and \(\tau(\zeta)\) has order \(n\). There are \(|\Gamma|\) choices of \(\tau\), each giving \(n^r\) tuples. Thus \(|\Omega_{\mathfrak p}|=D\).

For \(a\in\mathcal A\) take the unique \(\sigma\in\Gamma\) with \(\sigma(\zeta)=\zeta^{q^a}\). It is the \(a\)-th power of arithmetic Frobenius in \(E/K\). Define \(\lambda(\omega,a)=(\sigma,b)\) by
\begin{equation}\label{fin:label}
 y_i^{q^a}=\tau(\zeta)^{b_i}\prod_j y_j^{M_{\sigma,ij}}
 \qquad(0\le i<r).
\end{equation}
The \(n\)-th powers on both sides agree by \(\tau(\sigma u_i)=\tau(u_i)^{q^a}\), which proves existence and uniqueness of each \(b_i\bmod n\).

For fixed \(a\), the multiplicity of each label with this \(\sigma\) can be computed in the algebra
\[
 (\mathcal O_E/\mathfrak p\mathcal O_E)[Y_0,\ldots,Y_{r-1}]
          /(Y_i^n-\bar u_i\mid 0\le i<r),
\]
where bars denote reduction on \(\mathcal O_{E,S_E}\). For \(u\in\mathcal O_{E,S_E}\) the denominator ideal
\(\mathfrak b=\{z\in\mathcal O_E\mid zu\in\mathcal O_E\}\)
is coprime to \(\mathfrak p\mathcal O_E\), since \(u\) is integral above \(\mathfrak p\). Choose \(z\in\mathfrak b\) congruent to \(1\) modulo \(\mathfrak p\mathcal O_E\) by the Chinese remainder theorem and reduce \(zu\). This gives the residue of \(u\) at every prime above \(\mathfrak p\), independently of \(z\).

Each \(Y_i\) is a unit since \(Y_i^n=\bar u_i\) is one. Take the quotient by all equations \eqref{fin:label}, using \(Y_i,\bar\zeta\) in place of \(y_i,\tau(\zeta)\). Its dimension over \(\kappa\) is the multiplicity. Indeed extending scalars to \(\overline\kappa\) preserves dimension and splits the original algebra into one copy of \(\overline\kappa\) for each pair \((\tau,y)\) by simple factorization. Exactly the factors satisfying every equation survive. The quotient dimension is computed by taking the span of products of the equations with basis vectors and subtracting its dimension from \(D\).

Divide \(M_{\sigma,ij}=nQ_{\sigma,ij}+R_{\sigma,ij}\) with \(0\le R_{\sigma,ij}<n\). For \(\lambda=(\sigma,b)\in\Lambda\) set
\begin{align}
 Z_i(q,\lambda)
 &=\zeta^{b_i}\prod_j u_j^{Q_{\sigma,ij}}B_q(u_j)^{R_{\sigma,ij}},
 \qquad P_n(X)=\sum_{k=0}^{n-1}X^k, \nonumber\\
 V_q(\lambda)
 &=P_n(T_*\sigma(\zeta))\prod_{i=0}^{r-1}
       P_n\big(T_*^{n^{i+1}}Z_i(q,\lambda)\big).
 \label{fin:weight}
\end{align}
Only the exact units occur with negative exponents. For \(c\in C\) define
\begin{equation}\label{fin:local}
 A_{\mathfrak f,\mathfrak p}(c)=
 \frac{1}{D|\mathcal A|}
 \sum_{\omega\in\Omega_{\mathfrak p}}\sum_{a\in\mathcal A}
     \mathbf1_{[\mathfrak p]^a=c}\,V_q(\lambda(\omega,a))
\end{equation}
and set it equal to zero at finite primes in \(S\). Each coefficient belongs to \(E\). The power \(a\) acts on both the residue tuple and the ideal class.

Write \(V_\infty(\lambda)\) for the expression in \eqref{fin:weight} with \(B_q(u_j)\) replaced by the principal root \(\alpha_j=u_j^{1/n}\). Compute positive integers \(H_{\mathfrak f},J_{\mathfrak f}\) satisfying
\begin{equation}\label{fin:bounds}
 \max\big(|V_q(\lambda)|,|V_\infty(\lambda)|\big)\le H_{\mathfrak f},
 \qquad |V_q(\lambda)-V_\infty(\lambda)|\le J_{\mathfrak f}/q .
\end{equation}
To do this, assign a pair \((h,l)\) to each factor, bounding both moduli by \(h\) and their difference by \(l/q\). For \(B_q(u_j)\) use rational upper bounds from Lemma~\ref{fin:root}. For exact factors use a rational modulus bound and zero error. Add pairs componentwise for sums. For products use \((h,l)(h',l')=(hh',hl'+h'l)\), by subtracting one factor at a time. Take integer upper bounds on both components over the finite label set. In particular \(|A_{\mathfrak f,\mathfrak p}(c)|\le H_{\mathfrak f}\).

\begin{theorem}\label{thm:finite}
For every \(c\in C\) the series
\[
 \mathcal D_{\mathfrak f,c}(s)=(s-1)
     \sum_{\mathfrak p}\frac{\log \mathrm N\mathfrak p}{(\mathrm N\mathfrak p)^s}
            A_{\mathfrak f,\mathfrak p}(c)
 \qquad(\Re s>1)
\]
extends holomorphically across \(1\). Its values \(A_{\mathfrak f}(c)=\mathcal D_{\mathfrak f,c}(1)\) form a normal basis of \(K(\mathfrak f,I)/K\), with
\[
 \operatorname{Art}_{\mathfrak f,I}(b) A_{\mathfrak f}(c)=A_{\mathfrak f}(bc)
 \quad(b\in C),\qquad |A_{\mathfrak f}(c)|\le H_{\mathfrak f}.
\]
These values are computable to every prescribed absolute precision. Each \(\mathcal D_{\mathfrak f,c}\) is transcendental over \(\mathbb C(s)\).
\end{theorem}

\subsection{The field of radicals}
Put \(F=E(\alpha_0,\ldots,\alpha_{r-1})\). The \(u_i\) generate a subgroup of order \(n^r\) in \(E^\times/E^{\times n}\). In fact, if \(\prod_i u_i^{k_i}=v^n\) in \(E^\times\), then \(v\) has zero valuations outside \(S_E\). Comparing the free coordinates gives \(n\mid k_i\) for \(i>0\), and the torsion coordinate gives \(k_0\equiv nt\bmod w\) for some integer \(t\). Thus \(n\mid k_0\) also. The pairing \eqref{rec:5} of Section~\ref{sec:rec} gives \([F:E]=n^r\). The matrices \(M_\sigma\) show that all images of the roots under \(K\)-embeddings belong to \(F\). Thus \(F/K\) is Galois of degree \(D\). Each \(g\) in \(G=\operatorname{Gal}(F/K)\) has a unique label \(\lambda=(\sigma,b)\) with
\begin{equation}\label{fin:lift}
 g|_E=\sigma,\qquad g(\alpha_i)=\zeta^{b_i}\prod_j\alpha_j^{M_{\sigma,ij}}.
\end{equation}
Indeed these elements have the required \(n\)-th powers, and the images of the generators determine \(g\). The injection \(G\to\Lambda\) is bijective by the equal orders. Denote the element with label \(\lambda\) by \(g_\lambda\).

Let \(L=K(\mathfrak f,I)\). The group of \(EL/E\) embeds in \(C\), so it is abelian of exponent dividing \(n\). This extension is unramified at finite places outside \(S_E\) by base change. The character projections in the proof of \eqref{rec:5} have images spanning \(EL\) over \(E\). For a nonzero \(v\) in the image of one projection every automorphism over \(E\) multiplies \(v\) by an \(n\)-th root of unity. Hence \(v^n\in E^\times\), and at a finite place \(\mathfrak l\notin S_E\) with an extension \(\mathfrak L\) to \(EL\),
\[
 \operatorname{ord}_{\mathfrak l}(v^n)
   =\operatorname{ord}_{\mathfrak L}(v^n)
   =n\operatorname{ord}_{\mathfrak L}(v).
\]
The ideal with these outside exponents divided by \(n\) agrees there with a principal ideal \((b)\), \(b\in E^\times\), by the choice of \(S\). Then \((v/b)^n\) is an \(S_E\)-unit, so \(v/b\) is a product of powers of the \(\alpha_i\) times an \(n\)-th root of unity. This proves \(EL\subset F\). Restriction to \(L\) followed by inverse arithmetic reciprocity gives a surjection \(\rho:G\to C\).

At \(\mathfrak p\notin S\) the extension \(F/K\) is unramified by the simple reductions of \(X^n-u_i\) over \(E\). Let \(S_F\) be the places of \(F\) over \(S\). Each geometric residue map of \(F\) at \(\mathfrak p\) extends uniquely to the ring of \(S_F\)-integers since only primes away from \(\mathfrak p\) are inverted. It gives a pair in \(\Omega_{\mathfrak p}\) by restriction and evaluation on the \(\alpha_i\), which are units there. If two maps give the same pair, they differ by precomposition with an element of \(G\) fixing the residue map of \(E\), by Section~\ref{sec:algebra}. This element fixes \(E\) since \(E/K\) is unramified. It multiplies each \(\alpha_i\) by an \(n\)-th root of unity reducing to one, so fixes each \(\alpha_i\). The maps therefore agree. There are \(D\) maps and \(D\) pairs, proving bijectivity.

Let \(g_\omega\) be arithmetic Frobenius for the residue map corresponding to \(\omega\), so its action under the map is raising to \(q\). Comparison of \eqref{fin:label} and \eqref{fin:lift}, using distinct reductions of the roots of unity, gives
\begin{equation}\label{fin:compare}
 g_{\lambda(\omega,a)}=g_\omega^a,\qquad
 \rho(g_{\lambda(\omega,a)})=[\mathfrak p]^a .
\end{equation}
The second equality uses the restriction of Frobenius to \(L\). Uniform averaging over the maps gives uniform averaging over the conjugacy class, since precomposition by \(x\in G\) sends \(g_\omega\) to \(x^{-1}g_\omega x\).

\subsection{Averaging at the pole}
For any function \(f:G\to\mathbb C\) define
\[
 f^\circ(g)=\frac1{D|\mathcal A|}\sum_{x\in G}\sum_{a\in\mathcal A}f(xg^a x^{-1}).
\]
For \(\mathfrak p\notin S\) take any Frobenius \(g_{\mathfrak p}\) over \(\mathfrak p\). We evaluate the prime sum by holomorphic continuation to obtain
\begin{equation}\label{fin:average}
 \left.(s-1)\sum_{\mathfrak p\notin S}
   \frac{\log q}{q^s}f^\circ(g_{\mathfrak p})\right|_{s=1}
      =\frac1D\sum_{g\in G}f(g),\qquad q=\mathrm N\mathfrak p.
\end{equation}
The function \(f^\circ\) depends only on the conjugacy class of \(\langle g\rangle\). Indeed the units modulo \(D\) surject onto the units modulo every divisor \(m\) of \(D\), by lifting a unit modulo \(m\) to an integer congruent to one at all primes dividing \(D\) but not \(m\). Hence the powers sample all generators equally.

For each conjugacy class of cyclic subgroups choose a representative \(H\), and let \(\pi_H(g)\) count the fixed cosets of \(g\) on \(G/H\). For a generator of \(J\) this counts the \(xH\) with \(x^{-1}Jx\subset H\). Order both rows and columns by increasing order of the representative cyclic subgroups. The matrix of values is triangular, since inclusion at equal order forces conjugacy. Its diagonal entry at \(H\) is \([N_G(H):H]>0\), where \(N_G(H)\) is the normalizer of \(H\). Thus the \(\pi_H\) form a basis of the functions constant on the indicated classes of cyclic subgroups.

By Section~\ref{sec:algebra}, \(\pi_H(g_{\mathfrak p})\) counts primes of \(F^H\) of relative degree one over \(\mathfrak p\). In the logarithmic derivative \(-\zeta'_{F^H}/\zeta_{F^H}\), a prime of relative degree \(l\) contributes \(\sum_{j\ge1}l(\log q)q^{-ljs}\). The terms above \(S\) are finite in number after summing each geometric series and are regular for \(\Re s>0\). Elsewhere the terms with \(lj\ge2\) are bounded in total over a given \(\mathfrak p\) by a constant times \((\log q)q^{-2\Re s}\) on compact subsets of \(\Re s>1/2\). They give a holomorphic sum there. The simple pole of \(\zeta_{F^H}\) proved in Section~\ref{sec:rec} implies that the logarithmic derivative with the minus sign has residue one. Thus the left side of \eqref{fin:average} with \(\pi_H\) in place of \(f^\circ\) is one. Its group average also equals one, since each of the \([G:H]\) cosets is fixed by \(|H|\) elements. Finally \(g\mapsto g^a\) is a bijection with inverse given by the inverse exponent modulo \(D\), so averaging powers and conjugates preserves the group average. This proves \eqref{fin:average}.

Put
\[
 X(T)=P_n(T\zeta)\prod_{i=0}^{r-1}P_n(T^{n^{i+1}}\alpha_i)\in F[T].
\]
For each \(\lambda\), \(V_\infty(\lambda)=g_\lambda(X(T_*))\) by \(\alpha_j^n=u_j\) and \eqref{fin:lift}. Apply \eqref{fin:average} to \(f(g)=\mathbf1_{\rho(g)=c}\,g(X(T_*))\). By \eqref{fin:compare} and \eqref{fin:bounds}, the difference between \(A_{\mathfrak f,\mathfrak p}(c)\) and \(f^\circ(g_{\mathfrak p})\) is bounded by \(J_{\mathfrak f}/q\) at every good prime. The corresponding error series before multiplication by \(s-1\) converges normally for \(\Re s>0\). Hence
\begin{equation}\label{fin:trace}
 A_{\mathfrak f}(c)=\frac1D\sum_{\rho(g)=c}g(X(T_*))
  =\frac1D\operatorname{Art}_{\mathfrak f,I}(c)
       \big(\operatorname{Tr}_{F/L} X(T_*)\big).
\end{equation}
Here the fibre is a coset of \(\operatorname{Gal}(F/L)\). This gives the field inclusion, action and bound in Theorem~\ref{thm:finite}.

\subsection{The normal basis}
The coefficients of \(X(T)\) are the monomials
\(\zeta^j\prod_i\alpha_i^{e_i}\) with \(0\le j,e_i<n\), in positions \(j+\sum_i n^{i+1}e_i\). These positions are distinct by base-\(n\) expansion. The monomials span \(F\) over \(K\) by reducing powers of each generator. Every coefficient becomes integral after multiplication by \(B\), since \((b'_i\alpha_i)^n=(b'_i)^{n-1}(b'_iu_i)\) is integral.

For each character \(\chi\) of \(C\) consider
\[
 Q_\chi(T)=B\sum_{g\in G}\chi(\rho(g))\,(gX)(T),
\]
where \(g\) acts on coefficients. This polynomial is nonzero. Otherwise the \(K\)-linear map \(\sum_g\chi(\rho(g))g\) would vanish on a spanning set and hence on \(F\), contradicting independence of the embeddings as proved in Section~\ref{sec:rec}. Each weight belongs to \(\mu_n\subset E\), so the coefficients are algebraic integers in \(F\). Under any complex embedding an \(e_i\)-th power of an image of \(\alpha_i\) has modulus at most \(H_i\), since \(e_i<n\). Each coefficient therefore has all conjugates bounded by \(U\) from \eqref{fin:t}. The absolute norm of a nonzero coefficient has absolute value at least one, so its modulus is at least \(U^{1-dD}\). If \(\deg Q_\chi=k>0\), the lower terms at \(T_*\) have total modulus at most \(UT_*^k/(T_*-1)<U^{1-dD}T_*^k\). The leading term dominates. A nonzero constant also stays nonzero. Thus
\[
 \sum_{c\in C}\chi(c)A_{\mathfrak f}(c)=Q_\chi(T_*)/(BD)\ne0
\]
by \eqref{fin:trace}. In the Fourier convention of Section~\ref{sec:fibres}, this sum is \(|C|\widehat A_{\mathfrak f}(\chi^{-1})\).

The conjugate matrix has entries \(A_{\mathfrak f}(bc)\) for \(b,c\in C\). Invert the column indices to get \(A_{\mathfrak f}(bc^{-1})\). On the vector \((\chi(c)^{-1})_c\) the resulting matrix acts by the displayed nonzero sum, by substituting \(bc^{-1}\) for the summation variable. The characters form a basis by orthogonality. Thus the conjugate matrix is invertible. Applying every automorphism over \(K\) to a \(K\)-linear relation among these elements now forces every coefficient to be zero. Their number is \([L:K]\), proving normality.

In particular \(\mathcal D_{\mathfrak f,c}(1)\ne0\). For real \(s\ge 2\), bound \(q^{-s}\) by \(2^{2-s}q^{-2}\) in the series. Absolute convergence at \(2\) gives \(\mathcal D_{\mathfrak f,c}(s)=O(s2^{-s})\). In a polynomial relation over \(\mathbb C(s)\) clear the denominators and take out the common power of the function, leaving a nonzero polynomial in \(s\) as constant term. Cancellation is valid near \(1\), where the function is nonzero. By uniqueness of analytic continuation the resulting identity holds throughout the connected half-plane \(\Re s>1\). All other terms tend to zero on the positive real axis, which is impossible for that constant term.

\subsection{Two stopping rules}
First scan good primes in increasing order of norm. Whenever \(\lambda(\omega,a)=\lambda\), record \([\mathfrak p]^a\) at \(\lambda\). This entry equals \(\rho(g_\lambda)\) by \eqref{fin:compare}. Every label occurs, since applying \eqref{fin:average} to the indicator of \(g_\lambda\) gives \(1/D>0\), whereas a missing label would give zero. Thus after finitely many primes every entry is known. Formula \eqref{fin:trace} then evaluates the answer exactly in the field generated by the chosen roots.

For direct numerical evaluation use \(s_j=1+1/j\) and \(X_j=2^{j^2}\) for \(j\ge2\). Write \(P_j(c)\) for the sum defining \(\mathcal D_{\mathfrak f,c}(s_j)\) restricted to \(q\le X_j\). For each \(\lambda\in\Lambda\) form the mass
\[
 m_{j,\lambda}=
 \sum_{\substack{\mathfrak p\notin S\\q\le X_j}}
 \frac{\log q}{j q^{s_j}}\,
 \frac{\#\{(\omega,a)\in\Omega_{\mathfrak p}\times\mathcal A
                  \mid \lambda(\omega,a)=\lambda\}}{D|\mathcal A|}.
\]
By the same indicator calculation \(m_{j,\lambda}\to 1/D\). Indeed at most \(d\) primes have any given norm and the omitted mass is bounded by
\[
 \frac dj\int_{X_j}^\infty (\log x)x^{-1-1/j}\,dx
   =dX_j^{-1/j}(\log X_j+j)\longrightarrow0,
\]
since the integrand decreases on that interval. Replacing \(V_q\) by \(V_\infty\) in \(P_j(c)\) gives exactly
\(\sum_{\rho(g_\lambda)=c}m_{j,\lambda}V_\infty(\lambda)\) by \eqref{fin:compare}. Hence
\begin{equation}\label{fin:stop}
 |P_j(c)-A_{\mathfrak f}(c)|
 \le H_{\mathfrak f}\sum_{\lambda\in\Lambda}|m_{j,\lambda}-1/D|
        +\frac{2dJ_{\mathfrak f}}j .
\end{equation}
In fact the replacement costs at most
\(dJ_{\mathfrak f}j^{-1}\sum_{m\ge2}m^{-2}\log m\) by \eqref{fin:bounds}. The sum is at most \(\int_1^\infty x^{-3/2}\,dx=2\), since \(\log x\le\sqrt x\) for \(x\ge1\) by minimizing their difference.

Compute \(P_j(c)\) and the right side of \eqref{fin:stop} each within \(2^{-j}\). The only additional real quantities are positive rational powers and logarithms. Use bisection for the former and
\(\log q=2\sum_{k\ge0}x^{2k+1}/(2k+1)\), \(x=(q-1)/(q+1)\), for the latter. Integration of the geometric series for \(2/(1-x^2)\) gives the formula with tail from \(k=m\) bounded by \(2x^{2m+1}/(1-x^2)\). Stop when the computed right side plus \(2^{1-j}\) is below the required tolerance. This test uses all \(D\) masses including the zero ones and only the finite local sums. It terminates by the mass limits and proves the remaining assertion of Theorem~\ref{thm:finite}.

\section{Effective arithmetic and discriminants}\label{sec:effect}

\subsection{Algebraic numbers}

Represent a number field by an irreducible rational polynomial and a choice of one root specified by an isolating disk. Use rational real and imaginary parts for centers and rational radii. For deterministic choices one may use the following convention throughout. Encode integers by increasing absolute value with the nonnegative sign first, and rationals by reduced pairs with positive denominator. Order finite lists by length plus the sum of the codes of their entries, breaking ties lexicographically. At step \(j\) test the first \(j\) candidates to precision \(2^{-j}\) for strict inequalities and use exact tests for algebraic equalities. Take the first certified candidate in the first successful step. A requested error bound means absolute error and is a positive rational number.

Repeated greatest common divisors with the derivative separate the multiplicities of a polynomial, by factoring into linear factors over \(\mathbb C\). For a squarefree polynomial \(P\) of degree \(b\ge1\) with leading coefficient \(a\), seek \(b\) pairwise disjoint disks with centers \(c\) and arbitrarily small radii \(r\) satisfying \[
 |P(c)|<|a|r^b.
\] By the product of the distances from \(c\) to the roots, each disk contains at least one root, hence exactly one. Choose radii smaller than a third of the least separation when \(b>1\), then take centers sufficiently close to the roots. This proves termination. Refining inside an earlier disk preserves the chosen root. Arithmetic operations have annihilating polynomials obtained by taking products over the possible roots of the input polynomials, or by multiplication matrices in the corresponding finite tensor algebras. For division by a nonzero element reverse the nonzero-root polynomial to obtain one for the reciprocal. To test for zero, isolate the distinct roots of an annihilating polynomial and refine the inputs until the output enclosure lies in one disk. If zero is a root, the disk containing it is known. Thus differences, conjugation by reflection, and further refinement in the nonzero case decide equality, reality and real sign. Factoring a monic integral polynomial over the rationals is finite by bounding the coefficients of possible monic integral factors through the moduli of its roots. Denominators reduce to this case by scaling the variable. Composita of specified algebraic numbers can be computed by searching for a primitive linear combination and polynomial expressions for the generators in it. Finitely many embedding collisions exclude only finitely many parameters when adjoining two generators. This also constructs \(E\), all its embeddings over \(K\) and the action of \(\Gamma\).

For \(\zeta\) and \(u_0\) select among roots of unity by the convergent exponential series. For a positive \(u\) select its positive \(n\)-th root. For a nonreal \(u\) of nonnegative real part select the root \(z\) for which all \(\operatorname{Im}(z^k)\), \(1\le k\le n\), have the strict sign of \(\operatorname{Im}u\). In the upper half-plane the first multiple of \(\arg z\) to reach \(\pi\) is less than \(2\pi\), so this condition forces \(0<\arg z<\pi/n\). Conversely the principal root has the indicated signs. Conjugation gives the other case. Only the exact evaluation in Section~\ref{sec:finite} uses these last root selections.

\subsection{Ideals, units and ray classes}

The trace-dual argument of Section~\ref{sec:algebra} gives a finite list of cosets to check for integrality. Test one representative per coset by its minimal polynomial, which has integer coefficients for an algebraic integer by the conjugate description. Adding the integral representatives to the starting lattice gives the full integer ring and integer reduction gives its basis. Lattice enumeration gives all ideals up to the class bound proved in Section~\ref{sec:rec}. In detail one tests the subgroups of \(\mathcal O_k/m\mathcal O_k\) for stability under multiplication by the integral basis, for all indices \(m\) in the bound. Integer diagonal reduction from Section~\ref{sec:algebra} computes lattice membership and presentations. For the inverse of an ideal \(J\) use the intersection of the finitely many lattices \(b^{-1}\mathcal O_k\) for basis elements \(b\) of \(J\), computed by solving the resulting integer equations. For a nonzero integral ideal, successive divisions by primes of norm at most its norm suffice. For a fractional ideal first clear denominators and subtract the factorization of the principal denominator ideal. A proper nonzero ideal is prime exactly when no two nonzero elements of its finite quotient have product zero. The box constant for the class bound can be any sufficiently large integer verified by the strict volume inequality of Section~\ref{sec:rec}, using the embedding determinant for the covolume.

The roots of unity are exactly the integral elements all of whose conjugates have modulus one. Enumerate them in the bounded embedding box and select the distinguished generator by its angle. With the prescribed \(S\), or first with only the archimedean places, enumerate elements and retain the units outside \(S\). Search in parallel for a list whose logarithm vectors have rank \(|S|-1\). A nonzero minor can be certified by interval arithmetic, and the proved lattice property ensures termination. Rank zero uses the empty list. The parallelepiped of the list has bounded logarithms, so its representatives have bounded absolute values at the archimedean places and bounded denominators at the specified finite places. Take strictly larger rational bounds on the sums of the absolute coordinates of these vectors, exponentiate to bound the archimedean moduli, and divide by \(\log \mathrm N v\) at finite places to bound the valuations. A product of the corresponding rational primes to larger integer powers clears denominators. A finite box after clearing denominators contains all these representatives. Bounds on integral coordinates follow by the inverse embedding matrix. Enumerating this box and retaining all actual \(S\)-units, even outside the parallelepiped, supplies generators together with the list. For each generator a positive power lies in the subgroup of the list modulo torsion, by finite index. Search for this relation using equality in the field. The resulting rational coordinates modulo torsion, cleared of denominators, give a free basis by integer elimination. This also computes the exponent matrices by search in the resulting generators. Indeed if \(x^m=\xi\prod u_i^{a_i}\) in terms of the independent list and torsion \(\xi\), the coordinates are \(a_i/m\). They are unique and additive by independence. Keeping track of the integer column operations expresses the resulting basis by products of the actual units.

For a fractional ideal, test principality after clearing denominators. If an integral ideal \(\mathfrak a\) is principal, some generator has all its archimedean absolute values bounded by a computable constant times \((\mathrm N\mathfrak a)^{1/[k:\mathbb Q]}\), by the ordinary unit parallelepiped. Thus lattice search is decisive. For a ray test, one generator suffices once the finite image of the ordinary units in the residue and sign groups has been computed. To enumerate representatives, first make each ordinary representative coprime to the modulus by approximation. Multiply by principal ideals with generators ranging over the residue-unit and sign patterns. Each such pattern is obtained by approximation, with termination also possible by exhaustive search. This finite list surjects onto the ray group. Equivalence and multiplication now compute its table. The other ordinary data in the construction use the analogous computations in \(E\). In particular one may take all ideals up to the class bound as a generating list for the auxiliary field. These operations precede any use of the field of radicals.

\subsection{Counting by group and discriminant}

\begin{proposition}\label{prop:count}
Given a finite abelian group \(H\) of order \(m\) and a nonzero integral ideal \(\mathfrak d\subset O\), one can count the abelian extensions of \(K\) with group \(H\) and relative discriminant \(\mathfrak d\) up to \(K\)-isomorphism and produce a defining polynomial for each. The same holds for a prescribed absolute discriminant.
\end{proposition}

\begin{proof}
For a degree \(m\) extension \(L/K\), the relative discriminant is the ideal generated by determinants \(\det(\operatorname{Tr}_{L/K}(x_i y_j))_{i,j=1}^m\) for integral \(x_i,y_j\). Localizing and taking a local basis gives the same ideal by multilinearity and clearing denominators outside the prime. A separate degree requirement different from \(m\) gives the empty list.

Include all real places in a modulus \((\mathfrak f,I)\). At each \(v\mid\mathfrak d\) of residue characteristic \(p\) give the finite part the exponent \[
 f_v=a_v+v(m),\qquad a_v=1+\left\lfloor v(p)/(p-1)\right\rfloor .
\] All other exponents are zero. A prime outside the discriminant is unramified, since the trace pairing is then nondegenerate after reduction, and any nilpotent \(x\) would pair to zero with every \(y\). Indeed multiplication by \(xy\) lowers the filtration by the images of its successive powers and has zero diagonal in a basis adapted to that filtration. At each listed prime all \(m\)-th powers are killed by the reciprocity map. The logarithm isomorphism of Section~\ref{sec:rec} carries taking \(m\)-th powers to multiplication by \(m\), so
\[
 (1+\mathfrak p_v^{a_v})^m=1+\mathfrak p_v^{f_v}.
\] Thus every desired field lies in \(K(\mathfrak f,I)\).

Enumerate once each subgroup \(J\) of \(C(\mathfrak f,I)\) with quotient isomorphic to \(H\). Its fixed field has basis the sums of \(A_{\mathfrak f}(c)\) over the individual cosets of \(J\). Indeed these sums are invariant, independent by disjoint support on a basis, and have the required cardinality. The sum \(\gamma=\sum_{c\in J}A_{\mathfrak f}(c)\) generates the fixed field because its translates indexed by distinct cosets are distinct. The product of \(X\) minus each of the coset sums gives its irreducible polynomial over \(K\).

For exact calculations we may work in the auxiliary algebra \(E[Y_i]/(Y_i^n-u_i)_{i<r}\), a field by the degree proof, identifying \(Y_i\) with the chosen \(\alpha_i\). The first stopping rule and \eqref{fin:lift}--\eqref{fin:trace} give the coordinates of every sum in this algebra by exact arithmetic. The minimal polynomial of \(\gamma\) gives arithmetic in the relative basis \(1,\gamma,\ldots,\gamma^{m-1}\). Multiply these powers by the elements of a rational basis of \(K\) to obtain an absolute basis. Clear denominators to make its elements integral and use trace duality as above to find an absolute integral basis of the fixed field. It generates its integer ring as an \(\mathcal O_K\)-module. Form the ideal of all \(m\)-rowed minors of the relative trace pairing on these generators. Locally the integer ring is free of rank \(m\) over a discrete valuation ring. Each minor is the determinant on a local basis times two coordinate determinants, and some subset of the generators is a basis locally since a spanning set modulo the maximal ideal contains a basis and the corresponding determinant is a unit. Hence the ideal is the relative discriminant, including when no global relative integral basis exists. Keep exactly the subgroups giving \(\mathfrak d\). Distinct subgroups give distinct \(K\)-isomorphism classes by normality and Galois correspondence. This determines both existence and the count.

If one prescribes an absolute discriminant instead, enumerate the finitely many possible relative ideals by the identity \[
 |\Delta_L|=|\Delta_K|^{m}|O/\mathfrak d_{L/K}|.
\]
If \(|\Delta_L|/|\Delta_K|^m\) is not a positive integer, the list is empty. Otherwise enumerate ideals of precisely this norm.

To prove the identity, work over \(\mathbb Z_p\) for each rational prime \(p\). The product of the local relative bases is a basis over \(\mathcal O_K\otimes\mathbb Z_p\). In the trace pairing first apply its relative Gram matrix, whose determinant as a \(\mathbb Z_p\)-map is the norm of the relative determinant by scalar extension to a splitting field. Then apply the base trace pairing on each of the \(m\) coordinates. By the local norm formula the first determinant has valuation \(\sum_{v\mid p}f_{v/p}v(\mathfrak d_{L/K})\), the valuation of the ideal norm. The second has valuation \(m v_p(\Delta_K)\). This proves the identity, where the absolute discriminant is the determinant on an integral basis over \(\mathbb Z\). If a sign is prescribed, it is checked directly on the absolute trace matrix.
\end{proof}

\section{Conductors and averages over fibres}\label{sec:fibres}

\subsection{Projection to a conductor}
We use the same operations on two systems of functions \(Y_{\mathfrak f}\) on \(C(\mathfrak f,I)\), for all nonzero integral ideals \(\mathfrak f\). The prime data are \(Y_{\mathfrak f}=A_{\mathfrak f,\mathfrak p}\) at a fixed prime \(\mathfrak p\), with the zero convention of \eqref{fin:local}. The limiting data are \(Y_{\mathfrak f}=A_{\mathfrak f}\). In both cases \(\|Y_{\mathfrak f}\|_\infty\le H_{\mathfrak f}\). The operations up to and including \eqref{eq:fourier} are finite and linear in these data at each specified argument. We keep the same choices and constants in both sets of data.

For a surjection of finite abelian groups \(\pi:B\to B'\), write \(\operatorname{Inf}\) for pullback of functions and \(\operatorname{Av}\) for averaging on each fibre. On a character \(\chi\) of \(B\), the operator \(\operatorname{Inf}\operatorname{Av}\) is the identity if \(\chi\) factors through \(B'\) and zero otherwise, by summing on the kernel. With the convention
\[
 \widehat Y(\chi)=|B|^{-1}\sum_{b\in B}Y(b)\chi(b)^{-1},
 \qquad Y(b)=\sum_\chi\widehat Y(\chi)\chi(b),
\]
the coefficient of a descending character is unchanged by averaging. Pullback preserves the normalized coefficients of the characters downstairs. Both facts follow by partitioning the sum into fibres.

Write \(C_{\mathfrak m}=C(\mathfrak m,\Sigma)\) when \(\Sigma\) is fixed. For \(\mathfrak l\mid\mathfrak f\), let \(\Pi_{\mathfrak l}\) denote \(\operatorname{Inf}\operatorname{Av}\) on \(C(\mathfrak f,I)\) for the quotient \(C(\mathfrak l,I)\). Define
\begin{equation}\label{eq:cond}
 \beta_{\mathfrak f}=\frac{1}{2^{d+\omega(\mathfrak f)}(\mathrm N\mathfrak f)^2 H_{\mathfrak f}},
 \qquad
 U_{\mathfrak f}=\beta_{\mathfrak f}
   \operatorname{Av}_{I/\Sigma}
   \prod_{\mathfrak l\mid\mathfrak f,\ \mathfrak l\ {\rm prime}}
          (1-\Pi_{\mathfrak f/\mathfrak l})Y_{\mathfrak f}.
\end{equation}
Here \(\omega\) counts distinct prime ideal factors. The average is for \(C(\mathfrak f,I)\to C_{\mathfrak f}\). An empty product is the identity. All the projections in the product commute, being diagonal on the character basis.

A character of a ray group, viewed on \(C_K\), has a least finite modulus with all real places allowed. Indeed the product of the subgroups \(D\) in Section~\ref{sec:rec} for two moduli is the subgroup for the ideal sum and the intersection of the sign sets. This follows component by component from the nested local groups. It persists on passage to \(C_K\). Starting with one modulus, take the greatest common divisor of the admissible finite divisors of that modulus. Taking its greatest common divisor with any further admissible modulus shows minimality among all moduli. We call this least ideal for divisibility the finite conductor. If the original character is defined with signs \(\Sigma\), the same product argument shows that it descends to its finite conductor with signs \(\Sigma\).

Thus \eqref{eq:cond} retains exactly the coefficients indexed by characters of \(C_{\mathfrak f}\) with finite conductor \(\mathfrak f\), multiplied by \(\beta_{\mathfrak f}\). For the limiting data all these coefficients are nonzero by Theorem~\ref{thm:finite} and its normal basis calculation. For these data the functions before sign averaging take their values in \(K(\mathfrak f,I)\) and are translated by the ray group. Indeed the projections are rational averages commuting with translations. The values of the final average are fixed by the kernel of the sign quotient. They therefore belong to \(K(\mathfrak f,\Sigma)\) and have its translation law.

For either choice,
\begin{equation}\label{eq:ub}
 \sum_{\mathfrak f}\|U_{\mathfrak f}\|_\infty
 \le\sum_{\mathfrak f}2^{\omega(\mathfrak f)}\beta_{\mathfrak f}H_{\mathfrak f}
 =2^{-d}\zeta_K(2)\le1 .
\end{equation}
Indeed each \(1-\Pi\) has norm at most two. At a rational prime \(p\) there are at most \(d\) factors of the Euler product and each is bounded by \((1-p^{-2})^{-1}\). Moreover \(\sum_{m\ge1}m^{-2}\le 1+\int_1^\infty x^{-2}dx=2\).

\subsection{Trace and fibre averages}
On \(C_{\mathfrak f}\) and for a prime \(\mathfrak l\nmid\mathfrak f\) put
\[
 T_{\mathfrak l}u(c)=u([\mathfrak l]c),\qquad
 R_{\mathfrak l}=\frac{q_{\mathfrak l}-T_{\mathfrak l}^{-1}}{q_{\mathfrak l}-1},
 \qquad q_{\mathfrak l}=\mathrm N\mathfrak l.
\]
Use the pullback for the fixed sign set in the sums
\begin{align}
 V_{\mathfrak m}&=\sum_{\mathfrak f\mid\mathfrak m}
             \operatorname{Inf}_{\mathfrak f}^{\mathfrak m} U_{\mathfrak f},\nonumber\\
 Z_{\mathfrak m}&=\sum_{\mathfrak f\mid\mathfrak m}
   \operatorname{Inf}_{\mathfrak f}^{\mathfrak m}
       \left(\prod_{\mathfrak l\mid\mathfrak m,\ \mathfrak l\nmid\mathfrak f}
                  R_{\mathfrak l}\right)U_{\mathfrak f}.
 \label{eq:z}
\end{align}
The product runs over distinct prime ideals. On a character \(\chi\) its factors are
\((q_{\mathfrak l}-\chi([\mathfrak l])^{-1})/(q_{\mathfrak l}-1)\ne0\).
For every character of \(C_{\mathfrak m}\) a single summand can contribute to its coefficient, the one for its finite conductor. Hence in the limiting data every coefficient of each of \(V_{\mathfrak m},Z_{\mathfrak m}\) is nonzero. The values lie in \(K(\mathfrak m,\Sigma)\) and are translated by arithmetic reciprocity, since restriction to each smaller field is given by the quotient on ray groups. The rational translations in \(R_{\mathfrak l}\) commute with this action. The convolution matrix argument in Section~\ref{sec:finite} now shows that each of the two lists indexed by \(C_{\mathfrak m}\) is a normal basis.

For \(\mathfrak m\mid\mathfrak n\) and \(\Sigma\subseteq\Sigma^{\prime}\), take the sign set \(\Sigma^{\prime}\) upstairs and \(\Sigma\) downstairs. Fibre averaging gives
\begin{equation}\label{eq:avg}
 \operatorname{Av}V_{\mathfrak n}=V_{\mathfrak m},
 \qquad
 \operatorname{Av} Z_{\mathfrak n}=
   \prod_{\mathfrak l\mid\mathfrak n,\ \mathfrak l\nmid\mathfrak m}
       R_{\mathfrak l}\,Z_{\mathfrak m}.
\end{equation}
Indeed only characters downstairs survive. Their coefficients from \eqref{eq:cond} are unchanged by forgetting signs, since averaging along two successive surjections equals averaging along the composite. For a surviving character all factors at primes of \(\mathfrak m\) agree, leaving exactly the displayed product. In the limiting data averaging is the relative field trace divided by the relative degree. Finally \(\|R_{\mathfrak l}\|\le(q_{\mathfrak l}+1)/(q_{\mathfrak l}-1)\le q_{\mathfrak l}^2\) in the supremum norm. By \eqref{eq:ub},
\begin{equation}\label{eq:zbound}
                 \|Z_{\mathfrak m}\|_\infty\le (\mathrm N\mathfrak m)^2
\end{equation}
for both sets of data.

\subsection{Division points and their classes}
Let \(L\) be a nonzero fractional ideal. Its complexification is identified with \(\mathbb C^d\) by the chosen basis of \(O\). The torsion points of the additive quotient \(\mathbb C^d/L\) form \(K/L\), since a multiple of a representative must lie in \(L\).

For \(x\in K/L\) choose a nonzero representative \(v\in K\) positive at \(\Sigma\). Adding a sufficiently large positive rational integer belonging to \(L\) achieves this even at the zero point. Set \begin{equation}
 \mathfrak m=\{a\in O:av\in L\},\qquad
 c_L(x)=[(v)\mathfrak m L^{-1}]\in C_{\mathfrak m}.
 \label{eq:class}
\end{equation} At every prime the exponent of \(\mathfrak m\) is the positive part of \(v_{\mathfrak p}(L)-v_{\mathfrak p}(v)\). The indicated ideal is integral and prime to \(\mathfrak m\). For another such representative \(v+u\), \(u\in L\), the ratio \(1+u/v\) is positive at \(\Sigma\). At \(\mathfrak p\mid\mathfrak m\) we have \(v_{\mathfrak p}(u/v)\ge v_{\mathfrak p}(\mathfrak m)\), so its principal ideal does not change the class. Simultaneous scaling of \(L,v\) by any nonzero element positive at \(\Sigma\) preserves \eqref{eq:class}.

Every class at a given denominator occurs when \(L\) can vary. For an integral representative \(\mathfrak b\) prime to \(\mathfrak m\), take \(L=\mathfrak m\mathfrak b^{-1}\), \(v=1\). Then \(\operatorname{Ann}_O(1\bmod L)=O\cap L=\mathfrak m\) by prime factorization, and the label is \([\mathfrak b]\). Put
\[
        \mathcal Z_L(x)=Z_{\mathfrak m}(c_L(x)).
\]

Write \(\mathbb T_L=\mathbb C^d/L\). For \(J=\mathfrak a^{-1}L\), with \(\mathfrak a\) integral and nonzero, the quotient map \(\mathbb T_L\to \mathbb T_J\) has kernel \(J/L\) of size \(\mathrm N\mathfrak a\). Write \(\mathfrak g=\mathfrak m+\mathfrak a\) and \(\mathfrak m'=\mathfrak m/\mathfrak g\). Taking positive parts in the valuation formula and substituting in \eqref{eq:class} gives the image data \begin{equation}
 \left(\mathfrak m',\ [\mathfrak a/\mathfrak g]\,
                 c_L(x)|_{\mathfrak m'}\right).
 \label{eq:reduce}
\end{equation} The two remaining ideal factors \(\mathfrak a/\mathfrak g,\mathfrak m'\) are coprime.

\subsection{The mean on a fibre}
\begin{proposition}\label{prop:mean}
For every inclusion \(L\subseteq J\) of nonzero fractional ideals and every \(v\in K\), both sets of data satisfy
\begin{equation}
 \frac1{[J:L]}\sum_{u\in J/L}\mathcal Z_L(v+u)=\mathcal Z_J(v).
 \label{eq:mean}
\end{equation}
\end{proposition}
\begin{proof}
The means compose because adding representatives from fixed systems for \(J'/J\) and \(J/L\) gives exactly one representative of each coset in \(J'/L\). Factoring the integral ideal \(LJ^{-1}\), we may take \(J=\mathfrak p^{-1}L\). Put \(q=\mathrm N\mathfrak p\), \(O_{\mathfrak p}=\mathcal O_{K_{\mathfrak p}}\), \(L_{\mathfrak p}=L O_{\mathfrak p}\), and similarly for \(J\). Write \(\mathfrak m,c\) for the data of \(v\bmod J\). Locally the lifts vary over the one-dimensional residue space \(J_{\mathfrak p}/L_{\mathfrak p}\) exactly once, since the natural map of the global quotient to this local quotient is injective and both have size \(q\). At other primes the lattices agree. Representatives may be made positive by adding elements of \(L\).

If \(e=v_{\mathfrak p}(\mathfrak m)>0\), all lifts have denominator \(\mathfrak p\mathfrak m\). If \(e=0\), just one lift is in \(L_{\mathfrak p}\) and has denominator \(\mathfrak m\) and label \([\mathfrak p]^{-1}c\) by \eqref{eq:reduce}. The other lifts have denominator \(\mathfrak p\mathfrak m\). In both cases the labels at the higher denominator project to \(c\) by \eqref{eq:reduce} and are uniform over that fibre. To see uniformity, divide the positive representatives of these lifts by a fixed one of them. At other primes of the modulus all ratios are congruent to one. At \(\mathfrak p\) they run exactly once through \[
 (1+\mathfrak p^e O_{\mathfrak p})/(1+\mathfrak p^{e+1} O_{\mathfrak p})
 \quad(e>0),\qquad
 (O/\mathfrak p)^\times\quad(e=0).
\] Indeed the fixed representative has valuation \(v_{\mathfrak p}(L)-1-e\) and the numerator varies by the residue space just described. In the ray quotient the ratios of the ideal labels are the images of the inverses of these local units. This follows by dividing the ideal idèle by the principal idèle of the ratio. The image is the whole kernel by the local definition of the two ray subgroups. Any kernel in this local parametrization simply repeats every label equally often.

Consequently for \(e>0\) the mean in \eqref{eq:mean} is the mean in \eqref{eq:avg}, with empty product. For \(e=0\) it is \[
 q^{-1}\big[(T_{\mathfrak p}^{-1}+(q-1)R_{\mathfrak p})Z_{\mathfrak m}\big](c)
 =Z_{\mathfrak m}(c).
\] This also explains why the correction in \eqref{eq:z} is forced by the one lower-denominator lift.\end{proof}

\section{An entire function for all moduli}\label{sec:entire}
\subsection{Common Fourier coefficients}

For coordinate vectors write \(\langle z,w\rangle=\sum_j z_j w_j\). For \(\eta\in (\mathbb Q/\mathbb Z)^d\) always take the representative in \([-\tfrac12,\tfrac12)^d\) and write \(e(t)=\exp(2\pi i t)\). Let \(r=r_\eta\) be its additive order. Its ideal conductor is \[
 \mathfrak h_\eta=\{a\in O:\langle\eta,ab\rangle\in\mathbb Z\text{ for all }b\in O\}.
\] It contains \(rO\), and is the largest ideal on which the additive character is trivial.  Indeed its defining condition is stable under multiplication by \(O\), and any ideal on which the character is trivial satisfies this condition. For the limiting data define \begin{equation}
 b_\eta=\frac1{\mathrm N\mathfrak h_\eta}
 \sum_{y\in O/\mathfrak h_\eta}
 \mathcal Z_{\mathfrak h_\eta}(y)
 e(-\langle\eta,y\rangle).
\label{eq:fourier}
\end{equation}
For the prime data at the prime \(\mathfrak p\) denote the result of the same operation by \(b_{\eta,\mathfrak p}\). All operations involve finitely many divisors of \(\mathfrak h_\eta\) and do not depend on the prime indexing the data. Theorem~\ref{thm:finite} and linearity give
\begin{equation}\label{eq:blimit}
 b_\eta=\lim_{s\downarrow1}(s-1)\sum_{\mathfrak p}
          \frac{\log \mathrm N\mathfrak p}{(\mathrm N\mathfrak p)^s}\,b_{\eta,\mathfrak p}.
\end{equation}
For both sets of data the same coefficient is obtained by replacing \(\mathfrak h_\eta\) throughout \eqref{eq:fourier} by any nonzero integral ideal \(D\subseteq\mathfrak h_\eta\). Group the terms over \(O/\mathfrak h_\eta\), using \eqref{eq:mean} on each fibre and the constancy of the exponential there. Each point modulo \(\mathfrak h_\eta\) in that sum has denominator dividing \(\mathfrak h_\eta\). Thus \eqref{eq:zbound} gives
\[
       |b_\eta|,\ |b_{\eta,\mathfrak p}|
           \le (\mathrm N\mathfrak h_\eta)^2\le r^{2d}.
\]

For the limiting data put \begin{equation}
 P_D(z)=\sum_{\eta:\ D\subseteq\mathfrak h_\eta}
                  b_\eta\,e(\langle\eta,z\rangle).
\label{eq:poly}
\end{equation}
The indices are precisely the additive characters of \(O/D\). Indeed the values on the basis elements are roots of unity, whose arguments divided by \(2\pi\) determine \(\eta\) modulo \(\mathbb Z^d\). The character descends precisely when it kills \(D\). Finite Fourier inversion gives \(P_D(y)=\mathcal Z_D(y)\) on \(O/D\). For all complex \(z\) and all ideals \(0\ne D\subseteq E\subseteq O\), \[
 \frac1{[E:D]}\sum_{u\in E/D}P_D(z+u)=P_E(z).
\] Indeed averaging keeps exactly the frequencies trivial on \(E\), whose coefficients are already common. The consistent choice of representatives of the frequencies matters away from the division grid.
\subsection{A divisor indicator of exponential type}

Write \(\operatorname{sinc}(t)=\sin(\pi t)/(\pi t)\), with value \(1\) at zero. For each integer \(r\ge1\) put \[
 D_r(t)=\frac1r\sum_{-r/2\le k<r/2}e(kt/r),\qquad
 g_r(w)=\frac{\pi w}{\sin(\pi w)}
 \begin{cases}
  1 & r\text{ odd},\\
  e(-w/2)& r\text{ even}.
 \end{cases}
\] The index \(k\) runs over integers, and \(g_r(0)=1\) by continuity. The least index is \(-(r-1)/2\) in the odd case and \(-r/2\) in the even case. Thus near zero \(D_r(t)=\operatorname{sinc}(t)g_r(t/r)\) by the geometric sum. Take \(M=3d+2\), let \(p_r\) be the Taylor polynomial of \(g_r\) at zero through degree \(M\), and put \[
 \mathcal B_r(t)=D_r(t)-\operatorname{sinc}(t)p_r(t/r).
\] Only two Taylor polynomials are needed. At each nonzero integer \(N\), \(\mathcal B_r(N)={\bf1}_{r\mid N}\). For all complex \(t\), \[
 |\mathcal B_r(t)|\le C_M e^{\pi|\operatorname{Im} t|}(|t|/r)^{M+1}.
\] Indeed if \(|t|/r\le1/2\) use the Taylor remainder on this disk, bounded by the Cauchy estimate on radius \(3/4\) for the two choices of \(g_r\). The bound for the sinc function follows from \(\operatorname{sinc}(t)=\int_{-1/2}^{1/2} e(vt)\,dv\). If \(|t|/r>1/2\), apply the same exponential bound to \(D_r\) term by term, and bound \(1+|p_r(t/r)|\) by a constant times \((|t|/r)^{M+1}\). The constants are effective, since \(|\sin\pi(a+ib)|^2=\sin^2\pi a+\sinh^2\pi b\) with \(\sinh x=(e^x-e^{-x})/2\) gives a positive lower bound on that circle. Indeed either \(|b|\ge1/4\) or \(1/2<|a|\le3/4\), so one may use the smaller of \(\sinh^2(\pi/4)\) and \(1/2\) for the squared modulus. If \(C\) bounds \(g_r\) there, the Taylor tail on \(|w|\le1/2\) is at most \(3C(4|w|/3)^{M+1}\).

\subsection{A single sum over prime ideals}
For a prime \(\mathfrak p\) put
\begin{equation}\label{eq:w}
 W_{\mathfrak p,\Sigma}(t,y)=
 \sum_{r_\eta^d<\mathrm N\mathfrak p} b_{\eta,\mathfrak p}\,
 \mathcal B_{r_\eta}(t)e(\langle\eta,y\rangle).
\end{equation}
This is a finite prescription. For a given frequency the ideal \(\mathfrak h_\eta\) is found by testing the pairing on an integral basis modulo \(r_\eta O\). For each residue in \eqref{eq:fourier} compute \eqref{eq:class}, use the divisors in \eqref{eq:z}, and apply \eqref{eq:cond} to the finite residue sums \eqref{fin:local}. All these divisors have norm at most \(r_\eta^d\). In particular \eqref{eq:w} uses just the prime data of Section~\ref{sec:fibres}.

\begin{proposition}\label{prop:analytic}
The right side of \eqref{eq:primeintro} exists locally uniformly in \(t,y\). It equals the entire function
\begin{equation}\label{eq:series}
 \mathcal R_\Sigma(t,y)=
 \sum_{\eta\in(\mathbb Q/\mathbb Z)^d} b_\eta \mathcal B_{r_\eta}(t)e(\langle\eta,y\rangle).
\end{equation}
\end{proposition}
\begin{proof}
At order \(r\) there are at most \(r^d\) frequencies. Their total absolute contribution to either \eqref{eq:w} or \eqref{eq:series} is at most
\begin{equation}\label{eq:tail}
 C_M |t|^{M+1}
 \exp\!\big(\pi|\operatorname{Im}t|+\pi\|\operatorname{Im}y\|_1\big)
 r^{3d-M-1}
\end{equation}
where \(\|z\|_1=\sum_i|z_i|\). The exponent of \(r\) is \(-3\). This proves local uniform convergence of \eqref{eq:series}, and absolute convergence of the prime sum for \(\Re s>1\) by the prime count in Section~\ref{sec:algebra}. For real \(s>1\) its total scalar weight is bounded by
\[
 (s-1)\sum_{\mathfrak p}(\log \mathrm N\mathfrak p)(\mathrm N\mathfrak p)^{-s}
 \ \le\ -(s-1)\zeta'_K(s)/\zeta_K(s)\ \longrightarrow\ 1,
\]
using the positive prime-power expansion and the simple pole. Thus the tails in the frequency order are uniformly small on compact sets as \(s\downarrow1\). At each fixed frequency the cutoff in \eqref{eq:w} removes only finitely many primes, whose contribution tends to zero. Now apply \eqref{eq:blimit} to the finite set of remaining frequencies up to any fixed order, then let the order tend to infinity. This proves the proposition.
\end{proof}

For each subset \(\Sigma\subseteq I\) put
\[
 p_\Sigma(v)=\prod_{i\in\Sigma}v_i\prod_{i\in I\setminus\Sigma}(1-v_i),
 \qquad
 \mathcal R_K(t,y,v)=\sum_{\Sigma\subseteq I}p_\Sigma(v)\mathcal R_\Sigma(t,y).
\]
These are the indicator polynomials on \(\{0,1\}^{I}\), including the empty product when \(I\) is empty. This gives \eqref{eq:primeintro}. The tail after integral order \(R\ge1\) in \eqref{eq:series} is bounded by the prefactor in \eqref{eq:tail} times \(1/(2R^2)\) by integration. For \(\mathcal R_K\) multiply this bound by \(\sum_\Sigma|p_\Sigma(v)|\le\prod_{i\in I}(1+2|v_i|)\). For the finitely many terms retained, \eqref{eq:fourier} uses finite rational operations, roots of unity and the computable values of Theorem~\ref{thm:finite}. The Taylor polynomials are obtained by power series division with constant denominator term one after cancelling \(\pi w\). The sinc series at zero eliminates division by a possibly small input. Thus, given rational approximations to the inputs to any precision, first bound their moduli from above and truncate by \eqref{eq:tail}, then refine the finite sums until their combined enclosure has the required accuracy.

\subsection{The arithmetic samples}
If \(N\ge1\) is an integer, precisely the frequencies with \(r_\eta\mid N\) have nonzero selector. These are the characters trivial on \(NO\). Thus \(\mathcal R_\Sigma(N,z)=P_{NO}(z)\) for all complex \(z\), and at \(y\in O\)
\begin{equation}\label{eq:sample}
 \mathcal R_K(N,y,\mathbf1_\Sigma)=\mathcal Z_{NO}(y)=\mathcal Z_O(y/N),
\end{equation}
by Fourier inversion and the positive scaling in \eqref{eq:class}. The denominator of \(x=y/N\bmod O\) has exponents
\(\max(0,v_{\mathfrak p}(N)-v_{\mathfrak p}(y))\), so \eqref{eq:z} proves normality in the stated field. Conversely, for a given \(\mathfrak m\), take \(N=|O/\mathfrak m|\). Since \(NO\subseteq\mathfrak m\), the integers
\(a_{\mathfrak p}=v_{\mathfrak p}(N)-v_{\mathfrak p}(\mathfrak m)\)
are nonnegative. For each \(\mathfrak p\mid NO\) impose a nonzero residue in \(\mathfrak p^{a_{\mathfrak p}}/\mathfrak p^{a_{\mathfrak p}+1}\) on \(y\). The Chinese remainder construction gives all these valuations simultaneously. For \(\mathfrak m=O\) take \(y=1\). At all primes outside \(NO\) the exponent of the denominator is zero.

For \(\mathfrak a\) as in \eqref{eq:artin}, \(AO\subseteq\mathfrak a\), whence \(Au\in O\) for \(u\in\mathfrak a^{-1}\). The fraction with numerator \(Ay+NAu\) and denominator \(NA\) represents \(x+u\). By \eqref{eq:sample} and \eqref{eq:mean}, the right side of \eqref{eq:artin} equals \(\mathcal Z_{\mathfrak a^{-1}}(x)\). Its label is \([\mathfrak a]c_O(x)\) by \eqref{eq:reduce}, proving \eqref{eq:artin}. For arbitrary nonzero integral \(\mathfrak a\) the same computation gives the value at the modulus and class in \eqref{eq:reduce}. Each class has an integral representative prime to the modulus by Section~\ref{sec:rec}. Summing \eqref{eq:artin} over a subgroup yields a normal generator of its fixed field, since sums over distinct cosets have disjoint supports on a basis and their number equals the degree.

For \(y=1\) the denominator is \(NO\). These ideals with all real places are cofinal by \( |O/\mathfrak m|O\subseteq\mathfrak m\). Theorem~\ref{thm:rec} proves the assertion about \(K^{\rm ab}\). The degrees for \(NO\) are unbounded even for fixed \(\Sigma\). Indeed \(K(\mu_N)\subseteq K(NO,I)\) by the cyclotomic congruence in Section~\ref{sec:rec}. Infinitely many roots of unity cannot have bounded absolute degree, since for bounded degree their integral minimal polynomials have bounded coefficients by expanding the product over roots of modulus one. The degree over \(K\) is at least the absolute degree divided by \(d\). Forgetting signs reduces the degree by at most \(2^{|I|}\), since the quotient kernel is the image of the corresponding sign groups.

For fixed \(\Sigma\), an entire function algebraic over the rational function field of its variables is a polynomial. To see this, clear denominators in a relation and restrict it to a line through the origin on which the leading coefficient in the function remains nonzero as a polynomial. Outside a disk the ratios of the other coefficients to the leading one are \(O((1+|t|)^b)\), with \(b\) the maximum total degree of a coefficient before restriction. A root of a monic polynomial is bounded by one plus the maximum modulus of the lower coefficients by geometric summation. Coefficient estimates on arbitrarily large circles therefore kill all Taylor terms above degree \(b\) on that line. The excluded directions satisfy a nonzero polynomial equation and have empty interior by successive univariate root bounds. Thus all homogeneous terms above degree \(b\) vanish identically. Now a polynomial at integral arguments has values in the finite-dimensional \(K\)-space spanned by its coefficients. Intersecting this space with the algebraic closure of \(K\) gives a space with a finite basis of algebraic numbers, all contained in a finite extension. The unbounded degrees contradict this for \(\mathcal R_\Sigma\). They also contradict polynomiality, and hence algebraicity, for \(\mathcal R_K\) itself.

\begin{example}
Take \(K=\mathbb Q\) with the real place marked, and write \(Z(x)=\mathcal Z_{\mathbb Z}(x)\).
The positive generator identifies the ray group at \(m\) with
\((\mathbb Z/m\mathbb Z)^\times\), since two generators give the same residue exactly when their ratio is congruent to one. Reduction from \(14\) to \(7\) is an isomorphism, since each nonzero class modulo \(7\) has exactly one odd lift modulo \(14\). The two fields thus agree. For \(\mathfrak a=2\mathbb Z\) the two lifts of \(1/7\) are \(1/7\) and \(9/14\). The label \(9\) at \(14\) reduces to \(2\) at \(7\), and \(2^{-1}\equiv4\bmod7\). Applying \eqref{eq:avg} to this singleton fibre gives
\[
 Z(9/14)=2Z(2/7)-Z(1/7),\qquad
 \frac{Z(1/7)+Z(9/14)}{2}=Z(2/7).
\]
The inverse Artin element would give \(Z(4/7)\), a different member of the normal basis.
\end{example}

\subsection{Growth and uniqueness}
The bound in Theorem~\ref{thm:main} follows by separating the orders at \(2T\), where \(T=|t|\ge1\). For \(r\le2T\), use \(|D_r(t)|\le e^{\pi|\operatorname{Im}t|}\) and
\(|\operatorname{sinc}(t)|\le e^{\pi|\operatorname{Im}t|}/(\pi T)\).
Since \(T/r\ge1/2\), the two possible Taylor polynomials are bounded by \(C(T/r)^M\). After removing the exponential in \eqref{eq:tail}, the contribution is bounded by a constant times
\[
 \sum_{r\le2T}r^{3d}(1+T^{M-1}r^{-M})=O(T^{M-1}).
\]
The remaining orders contribute \(O(T^{M+1}\sum_{r>2T}r^{-3})=O(T^{M-1})\) by \eqref{eq:tail}. That estimate also treats \(T<1\). The finite sum over the signs is bounded as asserted on compact sets of \(v\). Since \(M-1=3d+1\), this completes the proof of Theorem~\ref{thm:main}.

\begin{proposition}
For fixed \(\Sigma\), the samples of \(\mathcal R_\Sigma\) at nonzero integral scales and integral numerators determine it uniquely among entire functions with the growth in Theorem~\ref{thm:main}, the following frequency condition and the following vanishing condition. At scale \(N\in\mathbb Z\setminus\{0\}\) the function of the numerator is a trigonometric polynomial with frequencies in the centered representatives of \((N^{-1}\mathbb Z/\mathbb Z)^d\). For every \(y\in\mathbb C^d\) its derivatives in \(t\) of orders \(0,\ldots,M\) vanish at \(t=0\).
\end{proposition}
\begin{proof}
The series has these properties by the selector and \eqref{eq:tail}. Its negative integral slices equal the corresponding positive ones with the numerator unchanged. For the difference of two extensions, finite Fourier inversion gives zero at each nonzero integral scale for every complex numerator. Fixing the numerator, divide the difference by \(\operatorname{sinc}(t)\). The singularities are removable because the nonzero integral zeros are simple. Outside disks of radius \(1/4\) about the integers, \(|\sin\pi t|\ge c e^{\pi|\operatorname{Im}t|}\) for some \(c>0\), by the sine modulus formula for \(|\operatorname{Im}t|\ge1\) and compactness modulo one in the remaining strip. Thus the quotient is \(O_y((1+|t|)^M)\), also inside the disks by the maximum modulus bound. The coefficient estimate makes it a polynomial of degree at most \(M\). Its coefficients through that degree vanish by the condition at zero.
\end{proof}

\section{Periodic interpolation and optimal growth}\label{sec:sharp}

\subsection{The growth constant}
Use the limiting data throughout this section. Fix \(\Sigma\) and retain the centered representatives
\(\eta\in[-1/2,1/2)^d\cap\mathbb Q^d\) of the frequencies in
\eqref{eq:fourier}. Use Euclidean norms in the chosen integral basis. Put
\[
 a_\eta=\|\eta\|_2,\qquad A_\Sigma=\sup_{b_\eta\ne0}a_\eta,\qquad
 M_F(R)=\max_{|t|^2+\|z\|_2^2\le R^2}|F(t,z)|.
\]
\begin{theorem}\label{thm:sharp}
For each nonzero fractional ideal \(L\) there is a computable entire
function \(\Psi_{L,\Sigma}(t,z)\) on \(\mathbb C\times\mathbb C^d\),
periodic in \(z\) with periods in \(L\), such that
\begin{align}
 \Psi_{L,\Sigma}(N,y/N)&=\mathcal Z_L(y/N)
   &&(N\in\mathbb Z_{>0},\ NL\subseteq O,\ y\in O),\label{eq:sharpgrid}\\
 \frac{1}{[J:L]}\sum_{u\in J/L}\Psi_{L,\Sigma}(t,z+u)
   &=\Psi_{J,\Sigma}(t,z)
   &&(L\subseteq J).\label{eq:sharpmean}
\end{align}
Here \(J\) runs over nonzero fractional ideals. The exact growth is
\[
 \lim_{R\to\infty}\frac{\log M_{\Psi_{L,\Sigma}}(R)}{R^2}
     =\pi\sqrt d/2 .
\]
Every entire \(F\) satisfying \eqref{eq:sharpgrid} in place of
\(\Psi_{L,\Sigma}\), with \(F(N,\cdot)\) periodic modulo \(L\)
at those integers \(N\), satisfies
\[
 \liminf_{R\to\infty}\frac{\log M_F(R)}{R^2}\ge\pi\sqrt d/2 .
\]
\end{theorem}

\subsection{Evaluation of the constant}
We show that \(A_\Sigma=\sqrt d/2\) for every sign set. The upper bound holds coordinate by coordinate.

Suppose first that \(d>1\) and let \(p>2d+1\) run through rational
primes unramified in \(K\). Write \(R=O/pO\), a product of finite
fields, and let \(\nu(a)\) be the determinant of multiplication by
\(a\in R^\times\) over \(\mathbb F_p\).
There is a character of \(C(pO,\Sigma)\) of finite conductor \(pO\).
Indeed compose the ideal norm modulo \(p\) with a character of
\(\mathbb F_p^\times\) of order \((p-1)/2\), obtained by sending a generator to \(e(2/(p-1))\). This character kills both signs. The determinant on an element locally congruent to one is one modulo \(p\), by Section~\ref{ss:norm}. The absolute ideal norm of its principal ideal agrees with that determinant up to sign, so the composition descends. At any one residue field
factor of degree \(f\), take a generator of \(\mathbb F_p^\times\)
as scalar and take one elsewhere. A totally positive lift exists by
adding a large multiple of \(p\). Its principal ideal maps trivially
after deleting that factor of the modulus, but its norm reduces to
the \(f\)-th power of the generator, detected since \(f\le d<(p-1)/2\).

There is therefore some \(\eta\) with \(\mathfrak h_\eta=pO\) and
\(b_\eta\ne0\). Otherwise inclusion and exclusion in \eqref{eq:poly}
at \(y=1\) would express \(Z_{pO}([O])=\mathcal Z_{pO}(1)=P_{pO}(1)\) as a sum with signs
of \(P_D(1)\) for proper divisors \(D\) of \(pO\). Indeed the smaller
frequency sets intersect according to ideal sums. More precisely, if \(\mathcal P\) is the set of primes dividing \(pO\), vanishing of all coefficients of conductor \(pO\) would give
\[
 P_{pO}(1)=\sum_{\varnothing\ne J\subseteq\mathcal P}(-1)^{|J|+1}
 P_{pO/\prod_{\mathfrak p\in J}\mathfrak p}(1).
\]
Each frequency whose conductor misses \(b>0\) factors has total weight \(1-(1-1)^b=1\). Each term \(P_D(1)=Z_D([O])\) on the right lies in \(K(D,\Sigma)\). Averaging its translates against the inverse
of the character just constructed gives zero by summation on the kernel,
whereas on the left it gives the nonzero character coefficient of \(Z_{pO}\), by the translation law of Section~\ref{sec:fibres}.

For \(a\in R^\times\) choose a totally positive lift \(u\).
Arithmetic reciprocity for \((u)\) on \(K(pO,I)\) sends
\(\mathcal Z_{pO}(y)\) to \(\mathcal Z_{pO}(ay)\) by
\eqref{eq:class}, and raises \(p\)-th roots of unity to \(\nu(a)\). Indeed a unit modulo \(pO\) preserves the denominator of \(y\bmod pO\) and multiplies the label by the class of \((u)\) at this denominator. The absolute norm of \(u\) reduces to \(\nu(a)\) by positivity. In \eqref{eq:fourier} at \(pO\) the normalizing factor is \(p^{-d}\), and after applying the automorphism one can replace \(ay\) by the summation variable.
Consequently it sends \(b_\eta\) to the coefficient indexed by
the character \(y\mapsto e(\langle\eta,\nu(a)a^{-1}y\rangle)\).
Let \(S\) be the orbit of the frequency \(\eta\) under these changes of argument as \(a\) runs through \(R^\times\). Then \(b_{\eta^\prime}\ne0\) for all \(\eta^\prime\in S\).
The action of \(R^\times\) by multiplication on the argument of
\(\eta\) has trivial stabilizer, since a stabilizer element \(b\)
would have \((b-1)R\) in the kernel of the character and
\(\mathfrak h_\eta=pO\). The kernel of \(a\mapsto\nu(a)a^{-1}\)
consists of scalars with \(a^{d-1}=1\). Thus
\[
 |S|\ge |R^\times|/(d-1)\ge(p-1)^d/(d-1).
\]
For \(k\in R\) let \(m(k)=|S|^{-1}\sum_{\eta'\in S}
e(\langle\eta',k\rangle)\). Orthogonality gives
\(\sum_{k\in R}|m(k)|^2=p^d/|S|\).
For any scalar \(a\in\mathbb F_p^\times\) we have \(\nu(a)a^{-1}=a^{d-1}\). Thus \(S\) is stable under precomposition with multiplication by \(a^{d-1}\).
For \(k\ne0\), the value \(m(k)\) repeats on at least
\((p-1)/(d-1)\) distinct arguments \(a^{d-1}k\) with
\(a\in\mathbb F_p^\times\). Hence it is \(O_d(p^{-1/2})\).

The mean on \(S\) of any fixed trigonometric polynomial on
\(\mathbb R^d/\mathbb Z^d\) therefore tends to its constant term. Indeed, each fixed nonzero integer frequency represents a nonzero vector modulo \(p\) for all sufficiently large \(p\).
For \(0<\epsilon<1/2\), take the polynomial
\(\prod_j\sin^{2m}(\pi x_j)\). Its constant term is
\((4^{-m}\binom{2m}{m})^d\ge(2m+1)^{-d}\), since the central
binomial coefficient is the largest. Outside
\(\{|x_j|>1/2-\epsilon\text{ for all }j\}\) in centered coordinates
it is at most \(\cos^{2m}(\pi\epsilon)\). Choose \(m\) large enough
that the latter bound is smaller than the constant term. For all
large \(p\) the orbit meets this set, proving the assertion.

For \(d=1\) use the basis \(1\), since negation preserves the
centered norm. Take a prime \(p\ge5\). Then
\(C(p\mathbb Z,I)=\mathbb F_p^\times\) via positive generators.
The kernel \(H\) of forgetting the unwanted signs is \(\{1\}\)
or \(\{1,-1\}\). Use the notation of Section~\ref{sec:finite}
at \(\mathfrak f=p\mathbb Z\), and put \(\zeta_p=e(1/p)\).
By the cyclotomic congruence and the inclusion in
Section~\ref{sec:finite}, \(\zeta_p\in K(p\mathbb Z,I)\subseteq F\),
with \(g(\zeta_p)=\zeta_p^{\rho(g)}\) under the identification by positive generators.
For \(1\le k<p\) set
\[
 W_k=1+\frac{p-1}{|H|}\sum_{s\in H}\zeta_p^{-ks}\in F .
\]
This is a nonzero algebraic integer. Indeed, vanishing would make the algebraic integer
\(\sum_{s\in H}\zeta_p^{-ks}\) equal to the rational number
\(-|H|/(p-1)\) strictly between \(-1\) and zero.

The contribution of the unit modulus to the values on
\(\mathbb Z/p\mathbb Z\) is constant, since its ray group is trivial.
On nonzero residues the other contribution is \(\beta_{\mathfrak f}\)
times the average of \(A_{\mathfrak f}\) over the corresponding coset of \(H\) minus
\(\beta_{\mathfrak f}\) times its full mean. It vanishes at zero.
The unit contribution is unchanged by \(R_{p\mathbb Z}\). Since
\(\sum_{y\ne0}\zeta_p^{-ky}=-1\), the subtraction contributes with a positive sign in
\[
 \frac{p b_{k/p}}{\beta_{\mathfrak f}}=
 \sum_{a\in\mathbb F_p^\times} A_{\mathfrak f}(a)
 \left(\frac1{|H|}\sum_{s\in H}\zeta_p^{-kas}+\frac1{p-1}\right).
\]
Here \(k/p\) denotes the frequency class modulo \(\mathbb Z\).
Thus equations
\eqref{fin:trace} and \eqref{eq:fourier} give
\[
 \frac{pD(p-1)B}{\beta_{\mathfrak f}} b_{k/p}
  = Q(T_*),\qquad
 Q(T)=\operatorname{Tr}_{F/\mathbb Q}(W_k B X(T))\in\mathbb Z[T].
\]
The polynomial is nonzero by the spanning property of the
coefficients of \(X\) and the nondegenerate trace pairing.
Every coefficient has modulus at most \(pU\) by \eqref{fin:t},
since all conjugates of \(W_k\) have modulus at most \(p\).
As \(U\ge D\ge4(p-1)\), we have \(T_*-1>pU\), so the leading
term dominates the rest. Thus every \(b_{k/p}\ne0\), giving
\(A_\Sigma=1/2\) by taking \(k=(p-1)/2\).

\subsection{An entire series}
Let \(L^*=\{\xi\in\mathbb R^d:\langle\xi,L\rangle\subseteq\mathbb Z\}\)
be the dual for the coordinate pairing. Define
\begin{equation}\label{eq:sharpseries}
 \Psi_{L,\Sigma}(t,z)=b_0+
 \sum_{n\ge1}\operatorname{sinc}(t-n)
 \sum_{\substack{\eta\ne0\\ n\eta\in L^*}}
 b_\eta\exp\!\big(\pi a_\eta(t^2-n^2)\big)e(\langle n\eta,z\rangle).
\end{equation}
Choose an integer \(c\ge1\) with \(cO\subseteq L\), by clearing
denominators in a basis of \(O\) relative to one of \(L\).
Then \(cn\eta\in\mathbb Z^d\) in the inner sum. Thus
\(a_\eta\ge1/(cn)\), and there are at most \((cn)^d\) terms, each
with \(|b_\eta|\le r_\eta^{2d}\le(cn)^{2d}\).

Write \(Y=\|\operatorname{Im}z\|_2\). On the ball defining \(M_F(R)\),
the logarithm of the absolute value of the product of the two exponentials
in \eqref{eq:sharpseries} is at most
\[
 \pi a_\eta(|t|^2-n^2+2nY)
 \le \pi a_\eta\big(R^2-(n-Y)^2\big).
\]
The first inequality uses
\(|\langle\eta,\operatorname{Im}z\rangle|\le a_\eta Y\),
which follows from
\(\|\operatorname{Im}z-a_\eta^{-2}
\langle\eta,\operatorname{Im}z\rangle\eta\|_2^2\ge0\). Also \(|\operatorname{sinc}(t-n)|\le e^{\pi R}\)
by its integral formula. For \(n>2R\) the factor
\(\exp(-\pi a_\eta(n-Y)^2)\) is at most \(\exp(-\pi n/(4c))\).
Consequently the series converges absolutely and uniformly on every
ball, and
\[
 M_{\Psi_{L,\Sigma}}(R)\le |b_0|+
 C_{c,d}(1+R)^{3d+1}\exp(\pi A_\Sigma R^2+\pi R).
\]

Beyond \(n>\max(2R,24cd)\) the ratios of successive majorants
\((cn)^{3d}\exp(-\pi n/(4c))\) are at most
\(\exp(3d/n-\pi/(4c))\le\exp(-1/(8c))\).
A geometric sum bounds the tail. The finite inner sums are computed by
testing the rational pairings on a basis of \(L\).

Every term is periodic modulo \(L\). Averaging over \(J/L\) keeps
precisely the characters with \(n\eta\in J^*\), proving
\eqref{eq:sharpmean} for all complex \(t,z\).
At a positive integer \(N\) only \(n=N\) survives in the outer sum.
If \(NL\subseteq O\), the frequency condition means that
\(\eta\) is trivial on \(NL\), and hence
\[
 \Psi_{L,\Sigma}(N,z)=P_{NL}(Nz).
\]
At \(z=y/N\), finite inversion gives
\(\mathcal Z_{NL}(y)=\mathcal Z_L(y/N)\) by positive rescaling.
In particular \(\Psi_{O,\Sigma}(N,z)=\mathcal R_\Sigma(N,Nz)\)
for every complex \(z\), by the common frequency polynomial.

\subsection{A lower bound from the division values}
Let \(F\) satisfy the hypotheses of the lower bound. Write
\(L=B\mathbb Z^d\) in the fixed coordinates, where the columns of \(B\)
form a basis of \(L\). Then \(L^*=B^{-\mathsf T}\mathbb Z^d\).
Set \(D_L=\max_{x\in[0,1]^d}\|Bx\|_2^2\) and
\(R_N=(2N^2+D_L)^{1/2}\). For \(NL\subseteq O\) and \(\xi\in L^*\)
define
\[
 c_\xi(N)=\int_{[0,1]^d}F(N,Bx)e(-\langle\xi,Bx\rangle)\,dx .
\]
Replacing \(Bx\) by \(Bx-isv\) in both factors preserves this integral
for real \(s\) and \(v\in\mathbb R^d\). Indeed, differentiating the
integrand in \(s\) gives the sum of its \(x_j\)-derivatives weighted by
\(-i(B^{-1}v)_j\), by holomorphy. The derivatives are continuous on
each compact parameter box, and each such integral of a derivative
vanishes by periodicity on opposite faces. For \(\xi\ne0\), take
\(s=N\) and \(v=\xi/\|\xi\|_2\), obtaining
\[
 |c_\xi(N)|\le M_F(R_N)\exp(-2\pi N\|\xi\|_2).
\]
For \(\xi=0\) the original integral gives the same estimate.

These coefficients are absolutely summable. In fact
\(\|B^{\mathsf T}\xi\|_1\le C_B\|\xi\|_2\) by the coordinate
triangle inequality, so the sum is bounded by a product of geometric
series times \(M_F(R_N)\). The resulting Fourier series equals
\(F(N,z)\) on \(\mathbb R^d\). To see this, in coordinates \(z=Bx\)
the continuous periodic difference has all Fourier coefficients zero
by termwise integration. Its integral against any translate of the
trigonometric polynomial
\[
 \prod_{j=1}^d K_m(x_j),\qquad
 K_m(u)=\frac1m\left|\sum_{k=0}^{m-1}e(ku)\right|^2
\]
over the unit cube is therefore zero. Each \(K_m\) is nonnegative
and has integral one by expansion. For \(0<\epsilon<1/2\),
geometric summation bounds \(K_m(u)\) by
\(1/(m\sin^2(\pi\epsilon))\) whenever \(u\) has distance at least
\(\epsilon\) from the integers.
The product has mass at most \(d/(m\sin^2(\pi\epsilon))\)
outside the box of coordinate distances less than \(\epsilon\)
from zero modulo one. Uniform continuity bounds the oscillation of
the difference in each translated box by a quantity tending to zero
with \(\epsilon\). Letting \(m\) tend to infinity and then
\(\epsilon\) tend to zero shows that the difference vanishes everywhere.

Fix \(\eta\ne0\) with \(b_\eta\ne0\). Choose \(h\in\mathbb Z_{>0}\)
with \(hL\subseteq O\) and let \(N\) run through the positive multiples
of \(h r_\eta\). Then \(NL\subseteq r_\eta O\subseteq\mathfrak h_\eta\).
By \eqref{eq:fourier} at period \(NL\), positive rescaling,
\eqref{eq:sharpgrid} and the Fourier series just proved,
\[
 b_\eta=\frac{1}{[O:NL]}\sum_{y\in O/NL}
      F(N,y/N)e(-\langle\eta,y\rangle)
       =\sum_{k\in\mathbb Z^d} c_{N(\eta+k)}(N).
\]
Indeed the average at frequency \(\xi\) is one precisely if
\(\xi/N-\eta\in\mathbb Z^d\), and zero otherwise.
Every \(N(\eta+k)\) belongs to \(L^*\) by the choice of \(N\).
The centered representative minimizes the absolute value in each
coordinate, including the possible ties at a half-integer. Hence
\[
 |b_\eta|\le M_F(R_N)\exp(-2\pi N^2a_\eta)
   \sum_{k\in\mathbb Z^d}\exp\!\big(-2\pi(\|\eta+k\|_2-a_\eta)\big).
\]
The last sum is finite since
\(\|\eta+k\|_2-a_\eta\ge d^{-1/2}\|k\|_1-2a_\eta\).
Taking logarithms gives \(\log M_F(R_N)\ge 2\pi N^2a_\eta-O_\eta(1)\).
Successive radii in this progression have ratio tending to one.
For \(R_N\le R<R_{N+hr_\eta}\) and \(N\) large, monotonicity gives
\[
 \frac{\log M_F(R)}{R^2}
 \ge\frac{2\pi N^2 a_\eta-O_\eta(1)}{R_{N+hr_\eta}^2}
 \longrightarrow\pi a_\eta .
\] Taking the supremum over \(\eta\) gives the lower bound
\(\pi A_\Sigma\). Together with the upper bound for
\eqref{eq:sharpseries}, this proves Theorem~\ref{thm:sharp}.

Combining the functions for all \(\Sigma\) by the indicator polynomials
in the sign variables gives the optimal constant
\(\pi\sqrt d/2\) on Euclidean balls in all variables when the same grid and periodicity conditions are imposed at each indicator.
Indeed these finitely many polynomials cost a factor \(O((1+R)^{|I|})\)
in the upper bound. For the lower bound, fixing a sign indicator
increases the required squared radius by at most \(|I|\).

\end{document}